\documentclass[11pt,reqno]{amsart}
\usepackage[margin=1.25in,heightrounded]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs,xcolor}
\usepackage[shortlabels]{enumitem}
\setlist[enumerate,1]{label=\textup{(\alph*)},ref=\textup{(\alph*)}}
\usepackage{tikz}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=green!40!black,urlcolor=blue!45!black,bookmarksnumbered=true,pdfusetitle]{hyperref}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{mainthm}{Theorem}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\Disc}{Disc}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\ind}{ind}
\DeclareMathOperator{\meas}{meas}
\DeclareMathOperator{\Area}{Area}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\tower}{tower}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\OK}{\mathcal{O}_K}
\newcommand{\M}{\mathfrak{M}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\mon}{\mathrm{mon}}

\title[Monogenic cubic fields ordered by discriminant]{Monogenic Cubic Fields Ordered by Discriminant: Density Zero and the $c^{\pm}X^{5/6}$ Law}
\author{Linh V. H. Le}
\address{Unaffiliated, USA}
\email{vhlinhle@gmail.com}
\date{\today}
\subjclass[2020]{Primary 11R16; Secondary 11R45, 11E76, 11D25, 11P21}
\keywords{monogenic fields, cubic fields, binary cubic forms, arithmetic statistics, abc inequality, Hall's conjecture, lattice point counting}

\begin{document}
\begin{abstract}
Alp\"oge, Bhargava and Shnidman recall the expectation that $100\%$ of number fields of each degree $d \ge 3$ are not monogenic. For $d = 3$, the number of monogenic cubic fields with $0 < \pm\Disc(K) \le X$ is $c^{\pm}X^{5/6} + O_\varepsilon(X^{2/3+\varepsilon})$ with explicit $c^{\pm} > 0$, against $\asymp X$ cubic fields, so the monogenic proportion is $\sim 12\zeta(3)c^{+}X^{-1/6}$, respectively $\sim 4\zeta(3)c^{-}X^{-1/6}$. Swaminathan independently obtained this asymptotic in every degree with an unspecified power saving; our error term is explicit, and the bulk count needs no $abc$-type input: fields with a monogenizer of Hessian invariant below $\frac14X^{2/3}$ number $c^{\pm}X^{5/6} + O(X^{2/3})$ by classical methods alone, while a rational $abc$ inequality and the Chan--Koymans cusp count bound the rest. Maximality is sieved over marked binary cubic forms via a Farey dissection at the nearly double root and sector counts in trace-zero lattices. The same method bounds the binary cubic forms representing a fixed $h \ne 0$ with an explicit error term (cf.\ Swaminathan's Theorem~1.9).
\end{abstract}
\maketitle

\section{Introduction}

A number field $K$ is \emph{monogenic} if $\OK = \Z[\theta]$ for some $\theta \in \OK$, called a \emph{monogenizer}. Quadratic fields are all monogenic, but in degree $3$ and higher monogenicity is a strong global condition. Alp\"oge, Bhargava and Shnidman~\cite{ABS} write that the assertion ``$\OK = \Z[\alpha]$'' is ``expected to be false for $100\%$ of number fields of any given degree $d \ge 3$, although this expectation has not been proven for any $d$''; their own theorem is that a positive proportion of cubic fields are not monogenic although they have no local obstruction to being so. In this note we prove the expectation for cubic fields, with an asymptotic formula and a power-saving error term; see also the contemporaneous work of Swaminathan~\cite{Swa26}, discussed at the end of this section.

For a sign $\pm$ let $N_3^{\pm}(X)$ be the number of isomorphism classes of cubic fields $K$ with $0 < \pm\Disc(K) \le X$, and let $N_{\mon}^{\pm}(X)$ be the number of those that are monogenic. By Davenport and Heilbronn~\ref{I:DH}, $N_3^{\pm}(X) \asymp X$. Put
\begin{equation}
  V_{\pm} := \Area\{(u, v) \in \R^2 : 0 < \pm(4u^3 - 27v^2) \le 1\}, \qquad c^{\pm} := \frac{9}{\pi^2}V_{\pm}.
\end{equation}
Here $c^{\pm} = \frac12\cdot\frac{6}{\pi^2}\cdot 3V_{\pm}$: up to $O_\varepsilon(X^{2/3+\varepsilon})$, $3V_{\pm}X^{5/6}$ is the number of monic cubics up to translation with $0 < \pm\Disc \le X$ (Corollary~\ref{cor:marked} with $a = 1$), $6/\pi^2 = \prod_p(1 - p^{-2})$ is the density of those with $\Z[\theta]$ maximal, and $\frac12$ accounts for the monogenizers $\theta$ and $-\theta$ of the same field. In closed form (Section~\ref{sec:constants}),
\begin{equation}\label{eq:closed}
  \begin{gathered}
  V_+ = \frac{2\sqrt{\pi}\,\Gamma(1/6)}{15\sqrt{3}\cdot 2^{2/3}\,\Gamma(2/3)}, \qquad V_- = \sqrt{3}\,V_+,\\
  c^{+} \approx 0.322196, \qquad c^{-} = \sqrt{3}\,c^{+} \approx 0.558060.
  \end{gathered}
\end{equation}

\begin{mainthm}[density zero]\label{thm:A}
\leavevmode
\begin{enumerate}[beginpenalty=10000]
\item We have $N_{\mon}^{\pm}(X) \ll X^{5/6}$. Hence for $X \ge 49$ both $N_{\mon}^{\pm}(X)/N_3^{\pm}(X)$ and $(N_{\mon}^{+} + N_{\mon}^{-})(X)/(N_3^{+} + N_3^{-})(X)$ are $O(X^{-1/6})$: ordered by absolute discriminant, in either signature or both together, $0\%$ of cubic fields are monogenic.
\item Fix $h \in \Z \setminus \{0\}$ and put $\sigma(h) := \sum_{g \ge 1,\ g^3 \mid h} g$. The number $\#\mathcal{O}_h^{\pm}(X)$ of $\GL_2(\Z)$-classes of integral binary cubic forms $F$ with $0 < \pm\Disc(F) \le X$ that represent $h$ over $\Z$ satisfies
\[
  \#\mathcal{O}_h^{\pm}(X) \le 3V_{\pm}\,\abs{h}^{-1/3}\sigma(h)\,X^{5/6} + O_{h,\varepsilon}\bigl(X^{2/3+\varepsilon}\bigr),
\]
while for $X \ge 49$ there are $\gg X$ classes of irreducible forms in the same range. So the proportion of classes representing $h$, among irreducible classes or among all classes of nonzero discriminant, for each sign or both together, is $O_h(X^{-1/6})$.
\end{enumerate}
\end{mainthm}

Part~(b) generalizes part~(a): by~\ref{I:DF}, $K$ is monogenic exactly when the class of binary cubic forms attached to $\OK$ represents $1$, so $h = 1$ recovers the bound $N_{\mon}^{\pm}(X) \le 3V_{\pm}X^{5/6} + O_\varepsilon(X^{2/3+\varepsilon})$. As an upper bound, part~(b) is subsumed by the asymptotic of Swaminathan~\cite[Theorem~1.9]{Swa26} for $n = 3$; what it adds is only the explicit exponent of the error term.

Our companion paper~\cite{Le26} treats the complementary problem in which binary forms over $\Q$ and imaginary quadratic fields are ordered by coefficient height rather than by discriminant, and proves exact asymptotics and the fixed-$h$ $100\%$ conjecture for Thue equations of every degree $n \ge 3$. Two of its ingredients overlap with ours. First, \cite[Theorem~1.4(c)]{Le26} already proves the cubic Hessian cap $\abs{4H_F(x_0, y_0)} \ll \abs{\Disc(F)}^{2+\varepsilon}$ at representations $F(x_0, y_0) = h$, via a pointed-line height inequality and without a separate $abc$ input; for $h = 1$ this covers the cap on $H(\theta)$ that Corollary~\ref{cor:cusp} takes from Theorem~\ref{thm:hall}, whereas Theorem~\ref{thm:hall} here derives the general Hall-type inequality $\abs{x} \ll_\varepsilon \abs{x^3 - y^2}^{2+\varepsilon}$ from rational $abc$.

Second, the transfer of large cubic data to Chan and Koymans's region through the Cayley covariants $(c_4, c_6) = (4H, 4G)$ is shared with \cite[Section~3]{Le26}, where \cite[Theorem~1.2]{CK26} is extended to rings of integers of imaginary quadratic fields; here we use the version over $\Z$ directly. Everything else in this note is new and not in~\cite{Le26}: the maximality sieve over marked forms, the Farey dissection, the sector counts, the multiplicity bound and the constants $c^{\pm}$.

For an algebraic integer $\theta$ of degree~$3$ with conjugates $\theta_1, \theta_2, \theta_3$ put $H(\theta) := \frac12\sum_{i<j}(\theta_i - \theta_j)^2$; it is the Hessian invariant of the minimal polynomial of $\theta$ (see~\eqref{eq:HG}). For real $T \ge 1$ let
\begin{equation}
  \cC(T) := \#\bigl\{(H, G) \in \Z^2 : 0 < \abs{4H^3 - G^2} \le 27T,\ H \ge \tfrac14T^{2/3}\bigr\},
\end{equation}
and let $N_\sharp^{\pm}(X)$ be the number of monogenic cubic fields with $0 < \pm\Disc(K) \le X$ all of whose monogenizers satisfy $H(\theta) \ge \frac14X^{2/3}$.

\begin{mainthm}[asymptotic]\label{thm:B}
For each sign and all $X \ge 2$\textup{:}
\begin{enumerate}
\item We have $N_{\mon}^{\pm}(X) = c^{\pm}X^{5/6} + N_\sharp^{\pm}(X) + O(X^{2/3})$ with an absolute implied constant. The proof of this part uses only the classical inputs~\ref{I:DF}, \ref{I:Dav}, \ref{I:Ded} of Section~\ref{sec:imports}, and no $abc$-type input.
\item We have $N_\sharp^{\pm}(X) \le \frac32\,\cC(X) \ll_\varepsilon X^{2/3+\varepsilon}$ for every $\varepsilon > 0$. Hence
\[
  N_{\mon}^{\pm}(X) = c^{\pm}X^{5/6} + O_\varepsilon\bigl(X^{2/3+\varepsilon}\bigr).
\]
\end{enumerate}
\end{mainthm}

Together with Davenport--Heilbronn, Theorem~\ref{thm:B} makes Theorem~\ref{thm:A}\,(a) exact: the proportion of monogenic fields among the cubic fields with $0 < \pm\Disc(K) \le X$ is asymptotic to $12\zeta(3)\,c^{+}X^{-1/6}$ for the sign $+$ and to $4\zeta(3)\,c^{-}X^{-1/6}$ for the sign $-$. Theorem~\ref{thm:B}\,(a) also gives, without~\ref{I:abc} or~\ref{I:CK}, the lower bound $N_{\mon}^{\pm}(X) \ge c^{\pm}X^{5/6} - O(X^{2/3})$.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1.6cm,y=0.58cm]
  \def\c{1.5}
  \foreach \s in {1,-1}{
    \fill[blue!25] plot[domain=0:2.2,samples=60] (\x,{\s*0.75*\x^1.5}) -- plot[domain=2.2:1.145,samples=60] (\x,{\s*0.75*sqrt(max(\x^3-\c,0))}) -- cycle;
    \fill[red!35] plot[domain=2.2:3.1,samples=40] (\x,{\s*0.75*\x^1.5}) -- plot[domain=3.1:2.2,samples=40] (\x,{\s*0.75*sqrt(\x^3-\c)}) -- cycle;
    \draw[thick,black!70] plot[domain=0:3.1,samples=80] (\x,{\s*0.75*\x^1.5});
  }
  \draw[->] (-0.2,0) -- (3.4,0) node[right] {$H$};
  \draw[->] (0,-4.6) -- (0,4.6) node[above] {$G$};
  \draw[dashed] (2.2,-4.4) -- (2.2,4.4) node[above] {\small $H = \tfrac14X^{2/3}$};
  \draw[<-] (1.25,-1.15) -- (0.9,-2.6) node[below] {\small bulk};
  \draw[<-] (2.78,3.35) -- (2.95,2.1) node[below] {\small cusp};
  \node[left] at (1.4,2.2) {\small $G^2 = 4H^3$};
\end{tikzpicture}
\caption{The region $0 < 4H^3 - G^2 \le 27X$ (shaded, not to scale) around the cuspidal cubic $G^2 = 4H^3$: the bulk $H < \frac14X^{2/3}$ (blue) and the cusp $H \ge \frac14X^{2/3}$ (red).}
\label{fig:cusp}
\end{figure}

\subsection*{Why the count is a lattice-point problem near a cusp}
A monic cubic $f = t^3 + b_1t^2 + b_2t + b_3$ has two translation invariants,
\[
  H = b_1^2 - 3b_2, \qquad G = -2b_1^3 + 9b_1b_2 - 27b_3, \qquad 4H^3 - G^2 = 27\Disc(f).
\]
A monogenic cubic field of discriminant at most $X$ in absolute value therefore gives an integer point $(H, G)$ of the region $0 < \pm(4H^3 - G^2) \le 27X$, which hugs the cuspidal cubic $4H^3 = G^2$ and has area $\asymp X^{5/6}$ (see Figure~\ref{fig:cusp}). This explains the exponent $5/6$, against $\asymp X$ cubic fields. The same region, with $(c_4, c_6) = (4H, 4G)$, governs elliptic curves ordered by discriminant~\cite{CK26}.

\subsection*{Architecture of the proof}
Counting points of the region by slices $H = \mathrm{const}$ costs $O(1)$ per slice, and this is efficient until the cusp $H \gg X^{2/3}$, where the region becomes thinner than the lattice. In the cusp, a Hall-type inequality derived from the rational $abc$ theorem of Alp\"oge, Anonymous and Claude~\cite{Alpoge} caps $H$ by $X^{2+\varepsilon}$, and Chan and Koymans's bound~\cite[Theorem~1.2]{CK26} counts the points there; this gives Theorem~\ref{thm:A} (Sections~\ref{sec:cusp}--\ref{sec:slicing}). This bulk/cusp split is due to Chan and Koymans~\cite[Section~1]{CK26}, who count elliptic curves ordered by discriminant with a lattice-point count for $c_4 \le X^{2/3}$, giving the main term plus $O(X^{2/3})$, their Theorem~1.2 in the cusp, and a cap $c_4 \ll_\varepsilon X^{2+\varepsilon}$ from Hall's conjecture or the $abc$ conjecture, giving the error $O_\varepsilon(X^{2/3+\varepsilon})$. What is new here is the adaptation to monic cubics: the maximality sieve over marked forms and the bound for the multiplicity excess.

Theorem~\ref{thm:B}\,(a) lives in the bulk $H < \frac14X^{2/3}$ and has two parts. First we sieve down to maximal orders $\Z[\theta]$ (Sections~\ref{sec:sieve}--\ref{sec:bulk}). The key observation is that the sieve condition has the same shape as the original problem: $\Z[\theta]$ fails to be maximal at a squarefree $q$ exactly when a translate of the minimal polynomial has the form $t^3 + c_1t^2 + qut + q^2v$, and the \emph{marked form} $(q, c_1, u, v)$ has the same invariants $(H, G)$ and discriminant $\Disc(f)/q^2$. These marked forms are counted by slicing for small $q$, by a Farey dissection at their nearly double root for medium $q$ (Section~\ref{sec:farey}), and order by order, as lattice vectors in thin sectors, for large $q$ (Section~\ref{sec:sectors}).

Second, a field may have several monogenizers. Writing $m_X(K)$ for the number of bulk monogenizers of $K$, counted up to $\theta \mapsto \pm\theta + k$ and conjugation (Section~\ref{sec:sieve}), Section~\ref{sec:multi} bounds the total excess $\sum_K\max(m_X(K) - 1, 0)$ by $O(X^{2/3})$. On each dyadic range $\abs{\Disc(K)} \asymp D_0$, monogenizers that are long compared with $D_0^{2/3}$ lie in the local cusp and are counted by the Farey bound, while short pairs become integer points of a hyperbolic box with a single congruence condition, via the Taylor expansion of the index form of the first monogenizer at the second.

Bhargava, Shankar and Wang~\cite{BSW} count monogenized cubic and higher-degree fields ordered by the naive height of the monic polynomial, where no cusp arises. Their Corollary~1.3 gives $\gg X^{1/2+1/n}$ monogenic $S_n$-fields of degree $n$ with $\abs{\Disc} < X$, and they conjecture that this exponent is optimal. For $n = 3$ this lower bound is $\gg X^{5/6}$; Theorem~\ref{thm:A}\,(a) proves the matching upper bound, so their conjectured exponent is optimal for $n = 3$, and Theorem~\ref{thm:B} gives the asymptotic constant. Independently and contemporaneously, Swaminathan~\cite{Swa26} counts integral binary forms of every degree $n \ge 4$ by discriminant and deduces, for monogenic fields of every degree $n \ge 3$, an asymptotic of order $X^{1/2+1/n}$ with an unspecified power saving~\cite[Theorem~1.8]{Swa26} and density zero~\cite[Corollary~24.1]{Swa26}. For cubic generators his argument passes through a quartic tail estimate~\cite[Theorem~1.11]{Swa26}, which rests on a counting form of the truncated height inequality and the bound of Alp\"oge, Anonymous and Claude for number fields unramified outside a given set of primes~\cite[Section~1.9]{Swa26}. Our proof is specific to $n = 3$, gives the explicit error $O_\varepsilon(X^{2/3+\varepsilon})$, uses no truncated height inequality, and confines its only Diophantine inputs~\ref{I:abc} and~\ref{I:CK} to the bound for $N_\sharp^{\pm}$, so that Theorem~\ref{thm:B}\,(a) is classical.

\section{Imported results}\label{sec:imports}

Implied constants are absolute unless subscripted. We use the following results in exactly the stated form.

\begin{enumerate}[label=\textup{(I\arabic*)},ref=\textup{(I\arabic*)}]

\item\label{I:abc} \emph{Rational $abc$}, due to Alp\"oge, Anonymous and Claude~\cite{Alpoge}. Let $\rad(m) := \prod_{p \mid m}p$, $\tower(0, x) := x$ and $\tower(k+1, x) := 2^{\tower(k, x)}$. For every $n \in \mathbb{N}$ and all positive integers $a, b, c$ with $\gcd(a, b) = 1$ and $a + b = c$,
\[
  c \le \tower(3, 12n + 90)\cdot\rad(abc)^{1 + \frac{1}{n+1}}.
\]

\item\label{I:CK} \emph{Chan--Koymans}~\cite[Theorem~1.2]{CK26}. For all real $X \ge 1$, $Z \ge X^{2/3}$ and $\varepsilon > 0$,
\[
  \begin{gathered}
  \#\{(c_4, c_6) \in \Z^2 : 0 < \abs{c_4^3 - c_6^2} \le 1728X,\ Z \le c_4 < 2Z,\ c_6 \ge 0\}\\
  \ll_\varepsilon Z^{\varepsilon}\bigl(X^{2/3} + X^{1/6}Z^{1/4}\bigr).
  \end{gathered}
\]

\item\label{I:DF} \emph{Delone--Faddeev correspondence}~\cite{DF64,GGS02}, \cite[Theorem~9 and Propositions~10--11]{BST13}. There is a discriminant-preserving bijection between isomorphism classes of cubic rings and $\GL_2(\Z)$-classes of integral binary cubic forms, under which orders in cubic fields correspond to forms irreducible over $\Q$.

\item\label{I:Dav} \emph{Davenport's theorem}~\cite{Dav51}. The number of $\GL_2(\Z)$-classes of irreducible integral binary cubic forms with $0 < \Disc < Y$ is $\frac{\pi^2}{72}Y + o(Y)$, and with $-Y < \Disc < 0$ it is $\frac{\pi^2}{24}Y + o(Y)$. With~\ref{I:DF}, there is an absolute constant $C_D$ such that for every real $Y > 0$ the number of isomorphism classes of orders $R'$ in cubic fields with $0 < \abs{\Disc(R')} \le Y$ is at most $C_DY$.

\item\label{I:DH} \emph{Davenport--Heilbronn}~\cite{DH71}. We have $N_3^{+}(X) \sim X/(12\zeta(3))$ and $N_3^{-}(X) \sim X/(4\zeta(3))$.

\item\label{I:Ded} \emph{Dedekind's criterion}~\cite{Ded1878}, \cite[Theorem~6.1.4]{Coh93}. Let $f \in \Z[t]$ be monic irreducible with root $\theta$, $p$ a prime, $\bar f = \prod_i\bar g_i^{e_i}$ the factorization in $\mathbb{F}_p[t]$ into distinct monic irreducibles, $g_i$ monic lifts, $g := \prod_ig_i$, $h$ a monic lift of $\bar f/\bar g$, and $F := (gh - f)/p$. Then $p \nmid [\mathcal{O}_{\Q(\theta)} : \Z[\theta]]$ if and only if $\gcd(\bar F, \bar g, \bar h) = 1$ in $\mathbb{F}_p[t]$.
\end{enumerate}

Input~\ref{I:DH} enters only through the denominators $N_3^{\pm}$.

\section{The cusp}\label{sec:cusp}

Since $\cC(T)$ counts points near the curve $4H^3 = G^2$ with $H$ large, we need an upper bound for $H$ in terms of $\abs{4H^3 - G^2}$. Hall's conjecture~\cite{Hal71} would give $H \ll_\varepsilon \abs{4H^3 - G^2}^{2+\varepsilon}$; the rational $abc$ theorem gives exactly this, also when $4H^3$ and $G^2$ share factors.

\begin{theorem}[Hall-type inequality]\label{thm:hall}
For $\varepsilon > 0$ put $n := \lceil 4 + 12/\varepsilon\rceil$, $K_n := \tower(3, 12n + 90)$ and $C_\varepsilon := (2K_n)^{2(n+1)/(n-4)}$. Then for all $x, y \in \Z$ with $x^3 \ne y^2$,
\[
  \abs{x} \le C_\varepsilon\,\abs{x^3 - y^2}^{2+\varepsilon}.
\]
\end{theorem}

\begin{proof}
We have $n \ge 5$ and $n - 4 \ge 12/\varepsilon$. Put $\delta := \frac{1}{n+1} \in (0, \frac16]$; then $1 - 5\delta = \frac{n-4}{n+1} > 0$, $\frac{2(1+\delta)}{1-5\delta} = 2 + \frac{12}{n-4} \le 2 + \varepsilon$, and $C_\varepsilon > 1$. Let $D := \abs{x^3 - y^2} \ge 1$. If $x \le 0$ then $D = \abs{x}^3 + y^2 \ge \abs{x}$, and if $x \ge 1$ and either $y = 0$ or $D \ge x^3$, then $D \ge x$. In these cases $\abs{x} \le D \le C_\varepsilon D^{2+\varepsilon}$.

In the remaining case $x \ge 1$, $y \ne 0$ and $1 \le D < x^3$. Put $y' := \abs{y}$, so that $y'^2 < 2x^3$. Let $g := \gcd(x^3, y'^2)$, which divides $D$, and let $A := x^3/g$, $B := y'^2/g$, $C := D/g$. These are positive integers with $\gcd(A, B) = 1$ and $A \ne B$. If $A > B$, then $B + C = A$ with $\gcd(B, C) = 1$, and~\ref{I:abc} gives $A \le K_n\rad(ABC)^{1+\delta}$. If $B > A$, then $A + C = B$ with $\gcd(A, C) = 1$, and~\ref{I:abc} gives $A < B \le K_n\rad(ABC)^{1+\delta}$. Multiplying by $g \le g^{1+\delta}$ we get
\[
  x^3 = gA \le K_n\bigl(g\rad(ABC)\bigr)^{1+\delta}.
\]

We claim that $g\rad(ABC)$ divides $xy'D$. For a prime $p$ let $e := v_p(x)$, $f := v_p(y')$, $w := v_p(D)$ and $m := v_p(g) = \min(3e, 2f) \le w$; then $v_p(g\rad(ABC)) = m + \mathbf{1}_{p \mid ABC}$. If $m = 0$ and $p \mid ABC$, then $p \mid x^3y'^2D$, so $e + f + w \ge 1$. If $m \ge 1$, then $e, f \ge 1$ and $e + f + w \ge m + 2$. This proves the claim. Hence $g\rad(ABC) \le xy'D < \sqrt{2}\,x^{5/2}D$, and since $2^{(1+\delta)/2} < 2$,
\[
  x^3 < 2K_n\,x^{\frac52(1+\delta)}D^{1+\delta}, \qquad\text{that is,}\qquad x^{\frac{1-5\delta}{2}} < 2K_nD^{1+\delta}.
\]
Raising this to the power $\frac{2}{1-5\delta} = \frac{2(n+1)}{n-4}$ and using $D \ge 1$ gives $x < C_\varepsilon D^{2+\varepsilon}$.
\end{proof}

\begin{corollary}[cusp count]\label{cor:cusp}
For every $\varepsilon > 0$ and every real $T \ge 1$ we have $\cC(T) \ll_\varepsilon T^{2/3+\varepsilon}$.
\end{corollary}

\begin{proof}
We may assume $\varepsilon \le 1$. The map $(H, G) \mapsto (c_4, c_6) := (4H, 4G)$ is injective, and $c_4^3 - c_6^2 = 16(4H^3 - G^2)$, so the image points satisfy $0 < \abs{c_4^3 - c_6^2} \le 432T \le 1728T$ and $c_4 \ge T^{2/3}$. By Theorem~\ref{thm:hall}, $c_4 \le Z_{\max} := C_\varepsilon(432T)^{2+\varepsilon}$.

We now cover $[T^{2/3}, Z_{\max}]$ dyadically, by the intervals $[Z_j, 2Z_j)$ with $Z_j := 2^jT^{2/3}$ and $0 \le j \le J := \lfloor\log_2(Z_{\max}/T^{2/3})\rfloor$, so that $J \ll_\varepsilon \log(2T)$. Since each $Z_j \ge T^{2/3}$, input~\ref{I:CK} (with $T$ in place of $X$, $Z = Z_j$ and exponent $\varepsilon/6$) bounds the points with $c_6 \ge 0$ and $c_4 \in [Z_j, 2Z_j)$ by
\[
  \ll_\varepsilon Z_j^{\varepsilon/6}\bigl(T^{2/3} + T^{1/6}Z_j^{1/4}\bigr);
\]
the points with $c_6 < 0$ are mapped injectively to points with $c_6 > 0$ by $c_6 \mapsto -c_6$. As $Z_j \ll_\varepsilon T^{2+\varepsilon}$, we have $Z_j^{\varepsilon/6} \ll_\varepsilon T^{\varepsilon/2}$ and $T^{1/6}Z_j^{1/4} \ll_\varepsilon T^{2/3+\varepsilon/4}$. Summing over $j$ gives $\cC(T) \ll_\varepsilon \log(2T)\,T^{2/3+3\varepsilon/4} \ll_\varepsilon T^{2/3+\varepsilon}$.
\end{proof}

\section{Marked forms, slicing, and Theorem~\ref{thm:A}}\label{sec:slicing}

For an integral binary cubic form $F = (a, b, c, d) := ax^3 + bx^2y + cxy^2 + dy^3$ put $\Disc(F) := b^2c^2 - 4ac^3 - 4b^3d - 27a^2d^2 + 18abcd$ and
\begin{equation}\label{eq:HG}
  \begin{gathered}
  H(F) := b^2 - 3ac, \qquad G(F) := -2b^3 + 9abc - 27a^2d,\\
  4H(F)^3 - G(F)^2 = 27a^2\Disc(F),
  \end{gathered}
\end{equation}
the last identity by direct expansion. If $a \ne 0$ then $F(t - \frac{b}{3a}, 1) = at^3 - \frac{H}{3a}t - \frac{G}{27a^2}$. So the translation $F(x, y) \mapsto F(x + ky, y)$, which replaces $(a, b)$ by $(a, b + 3ak)$, leaves $H$, $G$ and $\Disc$ unchanged. For an integer $a \ge 1$ let
\[
  \M_a := \{(a, b, c, d) \in \Z^4 : 0 \le b < 3a\},
\]
so that every integral form with leading coefficient $a$ has exactly one translate in $\M_a$. We think of $F \in \M_a$ as a form \emph{marked} at the point $(1, 0)$, where it takes the value $a$. For $a = 1$ these are the monic cubics $t^3 + b_1t^2 + b_2t + b_3$ with $b_1 \in \{0, 1, 2\}$.

For $T > 0$ and a sign $\pm$ define the slice function $\varphi_T(H) := \frac{1}{27}\meas\{G \in \R : 0 < \pm(4H^3 - G^2) \le 27T\}$ and put $H_0 := (27T/4)^{1/3}$. Explicitly,
\[
  \varphi_T^{+}(H) = \begin{dcases}0, & H \le 0,\\ \frac{4}{27}H^{3/2}, & 0 \le H \le H_0,\\ \dfrac{2T}{2H^{3/2} + \sqrt{4H^3 - 27T}}, & H \ge H_0,\end{dcases}
\]
and
\[
  \varphi_T^{-}(H) = \begin{dcases}0, & H \le -H_0,\\ \frac{2}{27}\sqrt{4H^3 + 27T}, & -H_0 \le H \le 0,\\ \dfrac{2T}{\sqrt{4H^3 + 27T} + 2H^{3/2}}, & H \ge 0.\end{dcases}
\]
In both cases $\varphi_T$ is continuous and \emph{unimodal} (non-decreasing up to its maximum, attained at $H_0$ or $0$ respectively, then non-increasing), and the set of $G$ in its definition is a union of at most two intervals. Moreover,
\begin{equation}\label{eq:phi}
  \begin{gathered}
  \varphi_T \le \tfrac{2}{3\sqrt{3}}T^{1/2}, \qquad \varphi_T(H) \le TH^{-3/2}\ \ (H > 0),\\
  \int_{\R}\varphi_T = 3V_{\pm}T^{5/6}, \qquad \int_Z^\infty\varphi_T \le 2TZ^{-1/2}\ \ (Z > 0).
  \end{gathered}
\end{equation}
For the second bound on $(0, H_0]$ in the case $+$, note that $\frac{4}{27}H^{3/2} \le TH^{-3/2}$ if and only if $H \le H_0$. For the integral, the substitution $(H, G) = (3T^{1/3}u, 27T^{1/2}v)$ has Jacobian $81T^{5/6}$ and turns $4H^3 - G^2$ into $27T(4u^3 - 27v^2)$; the last bound follows from the second.

\begin{lemma}[slicing]\label{lem:slicing}
Let $a \ge 1$ be an integer, $T > 0$, $J \subset \R$ a bounded interval of length $\abs{J}$, and $\Phi_J := \sup_J\varphi_T$. Put $\M_a(T; J) := \{F \in \M_a : H(F) \in J,\ 0 < \pm\Disc(F) \le T/a^2\}$. Then
\[
  \Bigl\lvert\#\M_a(T; J) - \frac{1}{a^2}\int_J\varphi_T\Bigr\rvert \le 2\abs{J} + 6a + \frac{6\Phi_J}{a}.
\]
\end{lemma}

\begin{proof}
Fix $b \in [0, 3a)$ and $c \in \Z$, and put $H := b^2 - 3ac$. As $d$ runs over $\Z$, the value $G = (-2b^3 + 9abc) - 27a^2d$ runs over one residue class modulo $27a^2$, and by~\eqref{eq:HG} the discriminant condition reads $0 < \pm(4H^3 - G^2) \le 27T$. The real $G$ satisfying it form at most two intervals of total length $27\varphi_T(H)$, and an interval of length $\ell$ contains $\ell/m + \vartheta$ members of a residue class modulo $m$, with $\abs{\vartheta} \le 1$. So the number of admissible $d$ is $\varphi_T(H)/a^2 + 2\vartheta_c$ with $\abs{\vartheta_c} \le 1$.

The condition $H \in J$ confines $c$ to an interval $J'$ of length $\abs{J}/(3a)$, which contains at most $\abs{J}/(3a) + 1$ integers. The function $c \mapsto \varphi_T(b^2 - 3ac)$ is continuous, unimodal on $J'$ and bounded by $\Phi_J$, and for a non-negative unimodal function $g$ on an interval $I$ one has $\abs{\sum_{n \in I \cap \Z}g(n) - \int_Ig} \le 2\sup g$ (on each monotone piece the sum and the integral differ by at most $\sup g$). Since $\int_{J'}\varphi_T(b^2 - 3ac)\,dc = \frac{1}{3a}\int_J\varphi_T$, the number of pairs $(c, d)$ for this $b$ equals $\frac{1}{3a^3}\int_J\varphi_T$ up to an error of at most $\frac{2\abs{J}}{3a} + 2 + \frac{2\Phi_J}{a^2}$. Summing over the $3a$ values of $b$ proves the lemma.
\end{proof}

\begin{corollary}[marked forms of bounded discriminant]\label{cor:marked}
For integers $a \ge 1$, real $Y \ge 1$ and $\varepsilon > 0$,
\[
  \#\{F \in \M_a : 0 < \pm\Disc(F) \le Y\} = 3V_{\pm}\,a^{-1/3}\,Y^{5/6} + O_\varepsilon\bigl(a\,(a^2Y)^{2/3+\varepsilon}\bigr).
\]
\end{corollary}

\begin{proof}
Let $T := a^2Y \ge 1$. By~\eqref{eq:HG}, $4H^3 = G^2 + 27a^2\Disc(F) \ge -27T$, so every counted $F$ has $H \ge -H_0$. Lemma~\ref{lem:slicing} with $J := [-H_0, \frac14T^{2/3})$, for which $\abs{J} \le \frac14T^{2/3} + 2T^{1/3}$ and $\Phi_J \le T^{1/2}$, gives $\#\M_a(T; J) = a^{-2}\int_J\varphi_T + O(T^{2/3} + a)$, and by~\eqref{eq:phi} $a^{-2}\int_J\varphi_T = 3V_{\pm}T^{5/6}a^{-2} + O(T^{2/3})$, where $T^{5/6}a^{-2} = a^{-1/3}Y^{5/6}$. For each fixed $b$ the map $(c, d) \mapsto (H, G)$ is injective, so the forms with $H \ge \frac14T^{2/3}$ number at most $3a\,\cC(T) \ll_\varepsilon aT^{2/3+\varepsilon}$ by Corollary~\ref{cor:cusp}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
For part~(a), let $K$ be monogenic with $0 < \pm\Disc(K) \le X$ and $\OK = \Z[\theta]$. After translating $\theta$ by an integer, its minimal polynomial is $t^3 + b_1t^2 + b_2t + b_3$ with $b_1 \in \{0, 1, 2\}$. The form $(1, b_1, b_2, b_3) \in \M_1$ has discriminant $\Disc(\Z[\theta]) = \Disc(K)$ and determines $K$. Corollary~\ref{cor:marked} with $a = 1$ gives $N_{\mon}^{\pm}(X) \le 3V_{\pm}X^{5/6} + O_\varepsilon(X^{2/3+\varepsilon})$. Divide by $N_3^{\pm}(X) \gg X$, which holds for $X \ge 49$ by~\ref{I:DH} since the smallest cubic discriminants are $-23$ and $49$.

For part~(b), note that $F(-x, -y) = -F(x, y)$, so a class represents $h$ if and only if it represents $-h$; we assume $h > 0$. Twisted and untwisted $\GL_2(\Z)$-orbits coincide, because $\gamma \mapsto (\det\gamma)\gamma$ is an automorphism of $\GL_2(\Z)$ and $F$ has odd degree, and both actions preserve $\Disc$. Let $[F] \in \mathcal{O}_h^{\pm}(X)$ with $F(x_0, y_0) = h$. Put $g := \gcd(x_0, y_0)$, so that $g^3 \mid h$, and $h_1 := h/g^3$.

Choose $\gamma \in \SL_2(\Z)$ with first column $(x_0, y_0)/g$; then $F \circ \gamma$ has leading coefficient $h_1$, and a translate $F_2$ of it lies in $\M_{h_1}$, with $F_2 \in [F]$ and $\Disc(F_2) = \Disc(F)$. Choosing one such $F_2$ for each class embeds $\mathcal{O}_h^{\pm}(X)$ into $\bigsqcup_{g^3 \mid h}\{F \in \M_{h/g^3} : 0 < \pm\Disc(F) \le X\}$, and Corollary~\ref{cor:marked} gives
\[
  \#\mathcal{O}_h^{\pm}(X) \le \sum_{g^3 \mid h}3V_{\pm}\,(h/g^3)^{-1/3}X^{5/6} + O_{h,\varepsilon}(X^{2/3+\varepsilon}) = 3V_{\pm}\,h^{-1/3}\sigma(h)X^{5/6} + O_{h,\varepsilon}(X^{2/3+\varepsilon}).
\]
By~\ref{I:Dav} there are $\gg X$ classes of irreducible forms with $0 < \pm\Disc \le X$ when $X \ge 49$ (for bounded $X$ use the forms $(1, -1, -2, 1)$ and $(1, 0, -1, -1)$, of discriminants $49$ and $-23$), and the classes of all forms of nonzero discriminant in that range are at least as numerous.
\end{proof}

\section{Maximality as a sieve over marked forms}\label{sec:sieve}

From now on we identify a monic cubic $f = t^3 + b_1t^2 + b_2t + b_3 \in \Z[t]$ with the form $(1, b_1, b_2, b_3)$; then $H(f) = b_1^2 - 3b_2$, $G(f) = -2b_1^3 + 9b_1b_2 - 27b_3$, and every monic integral cubic has exactly one translate $f(t + k)$ in $\M_1$, with the same $H$, $G$ and $\Disc$. For $q \ge 1$ call $r \in \Z$ a \emph{$q$-root} of $f$ if $q \mid f'(r)$ and $q^2 \mid f(r)$.

\begin{lemma}[the non-maximality conductor]\label{lem:conductor}
Let $f \in \Z[t]$ be a monic cubic with $\Disc(f) \ne 0$.
\begin{enumerate}
\item Being a $q$-root depends only on $r \bmod q$.
\item For a prime $p$ the cubic $f$ has at most one $p$-root modulo $p$, and if it has one then $p^2 \mid \Disc(f)$. Let $d(f)$ be the product of the primes $p$ for which $f$ has a $p$-root. Then $d(f)^2 \mid \Disc(f)$, and for every squarefree $q$ we have $q \mid d(f)$ if and only if $f$ has a $q$-root, which is then unique modulo $q$.
\item If $f$ is irreducible with root $\theta$ and $K = \Q(\theta)$, then $\Z[\theta] = \OK$ if and only if $d(f) = 1$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), if $q \mid f'(r)$ then $f(r + qk) \equiv f(r) + qkf'(r) \equiv f(r) \pmod{q^2}$ and $f'(r + qk) \equiv f'(r) \pmod q$. For~(b), a $p$-root is a multiple root of $\bar f \in \mathbb{F}_p[t]$, and a cubic has at most one multiple root. If $r$ is a $p$-root, write $f(t + r) = t^3 + At^2 + Bt + C$ with $p \mid B$ and $p^2 \mid C$; then every term of $\Disc(f) = A^2B^2 - 4B^3 - 4A^3C - 27C^2 + 18ABC$ is divisible by $p^2$. The statements for squarefree $q$ follow from~(a) and the Chinese remainder theorem.

For~(c), fix a prime $p$ and apply~\ref{I:Ded}. If $\bar f$ is squarefree, then $\bar h = 1$, so $p \nmid [\OK : \Z[\theta]]$, and $f$ has no $p$-root. Otherwise the repeated irreducible factor is linear, since $\deg f = 3$: either $\bar f = (t - \bar r)^2(t - \bar s)$ with $\bar s \ne \bar r$, and we take $g = (t - r)(t - s)$, $h = t - r$; or $\bar f = (t - \bar r)^3$, and we take $g = t - r$, $h = (t - r)^2$. In both cases $\gcd(\bar g, \bar h) = t - \bar r$ and $F(r) = -f(r)/p$, so $\gcd(\bar F, \bar g, \bar h) \ne 1$ if and only if $p^2 \mid f(r)$, that is, if and only if $r$ is a $p$-root. Hence $p \mid [\OK : \Z[\theta]]$ if and only if $p \mid d(f)$.
\end{proof}

The next proposition is the observation on which the sieve rests: a $q$-root is the same thing as a marked form with leading coefficient $q$, with the same invariants $(H, G)$.

\begin{proposition}[non-maximality as a marked overorder]\label{prop:overorder}
Let $q \ge 1$.
\begin{enumerate}
\item The map $(f, r) \mapsto F := (q, c_1, u, v)$, defined by $f(t + r) = t^3 + c_1t^2 + qut + q^2v$, is a bijection from the set of pairs $(f, r)$ with $f \in \M_1$, $0 \le r < q$ and $r$ a $q$-root of $f$ onto $\M_q$. It satisfies $H(F) = H(f)$, $G(F) = G(f)$ and $\Disc(F) = \Disc(f)/q^2$.
\item If moreover $f$ is irreducible, let $\theta$ be a root of $f$, and put $\eta := \theta - r$, $\beta := (\eta^2 + c_1\eta)/q$ and $R' := \Z + \Z\eta + \Z\beta$. Then $R'$ is an order of $\Q(\theta)$ with $[R' : \Z[\theta]] = q$ and $\Disc(R') = \Disc(f)/q^2$, and the class $\bar\theta$ of $\theta$ in $R'/\Z$ is primitive.
\item Let $(f, r)$ and $(\tilde f, \tilde r)$ be as in~(b), for $q$ and $\tilde q$, with orders $R'$, $\tilde R'$ and elements $\theta$, $\tilde\theta$. If a ring isomorphism $R' \to \tilde R'$ maps $\theta$ to $\tilde\theta + k$ for some $k \in \Z$, then $f = \tilde f$ and $q = \tilde q$.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(a), we have $c_1 = b_1 + 3r \in [0, 3q)$, $qu = f'(r)$ and $q^2v = f(r)$, so $F \in \M_q$. Conversely, given $(q, c_1, u, v) \in \M_q$, put $r := \lfloor c_1/3\rfloor \in [0, q)$ and $f(t) := g(t - r)$ with $g(t) := t^3 + c_1t^2 + qut + q^2v$; then $b_1(f) = c_1 - 3r \in \{0, 1, 2\}$, $f'(r) = qu$ and $f(r) = q^2v$. The two constructions are mutually inverse. By translation invariance $H(f) = H(g) = c_1^2 - 3qu = H(F)$ and $G(f) = G(g) = -2c_1^3 + 9c_1qu - 27q^2v = G(F)$, and~\eqref{eq:HG} applied to $f$ and to $F$ gives $27\Disc(f) = 4H^3 - G^2 = 27q^2\Disc(F)$.

For~(b), the relation $\eta^3 + c_1\eta^2 + qu\eta + q^2v = 0$ gives
\[
  \eta^2 = q\beta - c_1\eta, \qquad \eta\beta = -u\eta - qv, \qquad \beta^2 = -u\beta - v\eta - c_1v,
\]
so $R'$ is a ring of rank~$3$. The change of basis from $(1, \eta, \eta^2)$ to $(1, \eta, \beta)$ has determinant $1/q$, which gives the index and the discriminant, and $\bar\theta = \bar\eta$ is a basis vector of $R'/\Z$.

For~(c), the isomorphism extends to an isomorphism of fields, so $\tilde f(t) = f(t + k)$; both polynomials lie in $\M_1$, hence $k = 0$ and $\tilde f = f$. So the given isomorphism $R' \to \tilde R'$ sends $\theta$ to $\tilde\theta$, hence maps $\Z[\theta]$ onto $\Z[\tilde\theta]$, and therefore $q = [R' : \Z[\theta]] = [\tilde R' : \Z[\tilde\theta]] = \tilde q$.
\end{proof}

Fix $X \ge 2$ and a sign, and write $\varphi := \varphi_X$. For an interval $J$ and squarefree $q$ let
\[
  S_J(q) := \#\{f \in \M_1 : H(f) \in J,\ 0 < \pm\Disc(f) \le X,\ q \mid d(f)\}.
\]
By Lemma~\ref{lem:conductor}\,(b) each such $f$ has exactly one $q$-root in $[0, q)$, so Proposition~\ref{prop:overorder}\,(a) and Lemma~\ref{lem:slicing} (with $a = q$ and $T = X$) give
\begin{equation}\label{eq:SJ}
  S_J(q) = \#\M_q(X; J), \qquad \Bigl\lvert S_J(q) - \frac{1}{q^2}\int_J\varphi\Bigr\rvert \le 2\abs{J} + 6q + \frac{6\Phi_J}{q}.
\end{equation}

For large $q$ we will count marked forms through the overorders they define. This wins because $\abs{\Disc(R')} = \abs{\Disc(f)}/q^2 \le X/M^2$ shrinks quadratically in $M$, so that Davenport's bound~\ref{I:Dav} leaves only $O(X/M^2)$ orders to inspect. For $M \ge 1$ let $T_J(M)$ be the number of pairs $(f, q)$ with $f \in \M_1$ irreducible, $H(f) \in J$, $0 < \pm\Disc(f) \le X$, $q$ squarefree, $M \le q < 2M$ and $q \mid d(f)$. For an order $R'$ and $\alpha \in R' \setminus \Z$ with conjugates $\alpha_1, \alpha_2, \alpha_3$ put
\[
  H(\alpha) := \tfrac12\sum_{i<j}(\alpha_i - \alpha_j)^2, \qquad \Delta(\alpha) := \prod_{i<j}(\alpha_i - \alpha_j)^2, \qquad \ind(\alpha) := [R' : \Z[\alpha]].
\]
These depend only on the class $\pm\bar\alpha$ in $(R'/\Z)/\{\pm1\}$, and if $f$ is the minimal polynomial of $\alpha$ then $H(\alpha) = H(f)$ and $\Delta(\alpha) = \Disc(f) = \ind(\alpha)^2\Disc(R')$. Attach to each pair $(f, q)$ counted by $T_J(M)$ the order $R'$ of Proposition~\ref{prop:overorder}\,(b), formed with the $q$-root $r \in [0, q)$ of $f$; then $0 < \pm\Disc(R') \le X/M^2$. Choose for each pair an isomorphism $\lambda$ of $R'$ onto a fixed representative of its isomorphism class. By Proposition~\ref{prop:overorder}\,(c), distinct pairs with the same representative give distinct elements $\lambda(\bar\theta)$, and each class $\pm\bar\theta$ contains at most two of them. Therefore
\begin{equation}\label{eq:TJ}
  T_J(M) \le 2\sum_{[R']}\#\bigl\{\pm\bar\theta \text{ primitive in } R'/\Z : \ind(\theta) < 2M,\ H(\theta) \in J,\ \abs{\Delta(\theta)} \le X\bigr\},
\end{equation}
the sum running over one representative of each isomorphism class of orders in cubic fields with $0 < \pm\Disc(R') \le X/M^2$.

A monogenizer $\theta$ and $-\theta + k$ generate the same order but give two distinct elements of $\M_1$, so we count monogenizers in orbits of the following involution; this is the source of the factor $\frac12$ in $c^{\pm}$. For $f \in \M_1$ let $\iota(f) \in \M_1$ be the translate of $-f(-t)$, whose roots are the negatives of those of $f$. Then $\iota$ is an involution of $\M_1$ preserving irreducibility, $H$, $\Disc$ and $d$, and it has no irreducible fixed point: $-f(-(t - k)) = f(t)$ forces $b_1 = 0 = k$ and then $b_3 = 0$.

For a cubic field $K$ let $\cG(K)$ be the set of irreducible $f \in \M_1$ having a root $\theta \in K$ with $\Z[\theta] = \OK$. It is $\iota$-stable, and $K$ is monogenic if and only if $\cG(K) \ne \emptyset$. The minimal polynomial of a monogenizer $\theta$ of $K$ has exactly one translate $f$ in $\M_1$; it lies in $\cG(K)$, with $H(f) = H(\theta)$ and $\Disc(f) = \Disc(K)$. By Lemma~\ref{lem:conductor}\,(c) the sets $\cG(K)$ partition the irreducible $f \in \M_1$ with $d(f) = 1$.

We now separate bulk and cusp. Put $Z_1 := \frac14X^{2/3}$ and define the \emph{bulk} $\cP$ and the \emph{cusp} $\cP^\sharp$ by
\[
  \cP := \{f \in \M_1 \text{ irreducible} : d(f) = 1,\ 0 < \pm\Disc(f) \le X,\ H(f) < Z_1\},
\]
and $\cP^\sharp$ the same set with $H(f) \ge Z_1$ in place of $H(f) < Z_1$. Both are $\iota$-stable. For each $b_1 \in \{0, 1, 2\}$ the map $f \mapsto (H(f), G(f))$ is injective, and $4H^3 - G^2 = 27\Disc(f)$. Hence $\cP$ is finite, since on it $-27X \le 4H^3 < 4Z_1^3$ and $G^2 \le 4Z_1^3 + 27X$, and $\#\cP^\sharp \le 3\,\cC(X)$.

For a cubic field $K$ with $0 < \pm\Disc(K) \le X$ let $m_X(K) := \frac12\#(\cG(K) \cap \cP)$ be the number of $\iota$-orbits of $\cG(K)$ in the bulk, so that $\sum_Km_X(K) = \frac12\#\cP$. The fields counted by $N_\sharp^{\pm}(X)$ are exactly those with $m_X(K) = 0$ and $\cG(K) \ne \emptyset$, and each of them has an $\iota$-orbit in $\cP^\sharp$. Since $N_{\mon}^{\pm}(X) - N_\sharp^{\pm}(X) = \#\{K : m_X(K) \ge 1\}$, we obtain
\begin{equation}\label{eq:decomp}
  N_{\mon}^{\pm}(X) = \tfrac12\#\cP - \sum_K\max\bigl(m_X(K) - 1, 0\bigr) + N_\sharp^{\pm}(X), \qquad 0 \le N_\sharp^{\pm}(X) \le \tfrac32\,\cC(X).
\end{equation}
Theorem~\ref{thm:B}\,(a) thus reduces to two estimates in the bulk: $\frac12\#\cP = c^{\pm}X^{5/6} + O(X^{2/3})$ (Theorem~\ref{thm:bulk}) and $\sum_K\max(m_X(K) - 1, 0) \ll X^{2/3}$ (Theorem~\ref{thm:multi}).

\section{Medium moduli: a Farey dissection at the double root}\label{sec:farey}

On a shell $H \in [Z, 2Z)$ the slicing lemma becomes wasteful once $q^2 > XZ^{-3/2}$: for fixed $(b, c)$ the admissible $d$ then fill an interval of length less than $1$, and Lemma~\ref{lem:slicing} pays $O(1)$ for each of the roughly $Z$ pairs $(b, c)$. Such a form has two nearly equal roots, and it is better seen from a rational point $n/m$ close to them, where its Taylor coefficients are small and constrained by congruences.

\begin{lemma}[normal form at a critical point]\label{lem:normal}
Let $F = (q, b, c, d)$ be a real form with $q > 0$ and $H := H(F) > 0$. Put $s := \sqrt{H}$, $G := G(F)$ and $P(x) := F(x, 1)$, and for $\sigma \in \{+1, -1\}$ put
\[
  x_\sigma := \frac{-b + \sigma s}{3q}, \qquad \delta_\sigma := \frac{G + 2\sigma s^3}{27q^2}.
\]
Then for all real $t$,
\begin{equation}\label{eq:normal}
  P(x_\sigma + t) = -\delta_\sigma + \sigma s\,t^2 + q\,t^3,
\end{equation}
and $\delta_+ - \delta_- = \frac{4s^3}{27q^2}$ and $\delta_+\delta_- = -\frac{\Disc(F)}{27q^2}$. Consequently $\min(\abs{\delta_+}, \abs{\delta_-}) \le \abs{\Disc(F)}/(2H^{3/2})$.
\end{lemma}

\begin{proof}
By Section~\ref{sec:slicing}, $P(w - \frac{b}{3q}) = qw^3 - \frac{H}{3q}w - \frac{G}{27q^2}$. Substituting $w = \frac{\sigma s}{3q} + t$, the coefficient of $t^2$ is $\sigma s$, the coefficient of $t$ is $\frac{s^2}{3q} - \frac{H}{3q} = 0$, and the constant term is $\frac{\sigma s^3}{27q^2} - \frac{\sigma s^3}{9q^2} - \frac{G}{27q^2} = -\delta_\sigma$; this is~\eqref{eq:normal}. The formula for $\delta_+ - \delta_-$ is immediate, and $\delta_+\delta_- = \frac{G^2 - 4H^3}{729q^4} = -\frac{\Disc(F)}{27q^2}$ by~\eqref{eq:HG}. If $\abs{\delta_\sigma} \le \abs{\delta_{-\sigma}}$, then $\abs{\delta_{-\sigma}} \ge \frac12\abs{\delta_+ - \delta_-} = \frac{2s^3}{27q^2}$, so $\abs{\delta_\sigma} = \frac{\abs{\Disc(F)}}{27q^2\abs{\delta_{-\sigma}}} \le \frac{\abs{\Disc(F)}}{2s^3}$.
\end{proof}

So $x_\pm$ are the critical points of $P$, with critical values $-\delta_\pm$, and one critical value is at most $\abs{\Disc(F)}/(2H^{3/2})$ in absolute value: $P$ has a nearly double root.

\begin{lemma}[a form at a second point]\label{lem:second}
Let $F = (q, b, c, d) \in \Z^4$, $P(x) := F(x, 1)$, and let $n, m$ be coprime integers with $m \ge 1$. Put
\[
  \begin{gathered}
  a_0 := m^3P\bigl(\tfrac nm\bigr) = F(n, m), \qquad a_1 := m^2P'\bigl(\tfrac nm\bigr) = 3qn^2 + 2bnm + cm^2,\\
  a_2 := \tfrac m2P''\bigl(\tfrac nm\bigr) = 3qn + bm,
  \end{gathered}
\]
so that $F(nS + W, mS) = a_0S^3 + a_1S^2W + a_2SW^2 + qW^3$.
\begin{enumerate}
\item We have $a_0 \equiv qn^3 \pmod m$, $na_1 \equiv 2a_0 + qn^3 \pmod{m^2}$ and $n^2a_2 \equiv qn^3 + na_1 - a_0 \pmod{m^3}$. Hence, for fixed $(q, n, m)$, the coefficient $a_0$ lies in one residue class modulo $m$; $a_0$ determines $a_1$ modulo $m^2$; $(a_0, a_1)$ determines $a_2$ modulo $m^3$; and $(a_0, a_2)$ determines $a_1$ modulo $m^3$.
\item The tuple $(q, n, m, a_0, a_1, a_2)$ determines $(b, c, d)$.
\item We have $a_2^2 - 3qa_1 = m^2H(F)$ and $a_1^2 - 3a_0a_2 = m^2\cH_F(n, m)$, where $\cH_F(x, y) := (b^2 - 3qc)x^2 + (bc - 9qd)xy + (c^2 - 3bd)y^2$ is the Hessian of $F$; and $\Disc(a_0, a_1, a_2, q) = m^6\Disc(F)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), expanding gives $a_0 - qn^3 = m(bn^2 + cnm + dm^2)$, $na_1 - 2a_0 - qn^3 = -m^2(cn + 2dm)$ and $qn^3 + na_1 - a_0 - n^2a_2 = -dm^3$, and $n$ is invertible modulo $m^2$ and $m^3$. For~(b), $b = (a_2 - 3qn)/m$, then $c = (a_1 - 3qn^2 - 2bnm)/m^2$, then $d = (a_0 - qn^3 - bn^2m - cnm^2)/m^3$. The first two identities in~(c) follow by direct expansion, and the last is $\Disc(F \circ \gamma) = (\det\gamma)^6\Disc(F)$ for the substitution $(S, W) \mapsto (nS + W, mS)$, of determinant $-m$.
\end{proof}

\begin{proposition}[marked forms with a nearly double root]\label{prop:farey}
Let $Z \ge 1$ and $Y > 0$ be real, and let $q$ be an integer with $1 \le q \le Z^{3/4}$. Then
\[
  \#\{F \in \M_q : Z \le H(F) < 2Z,\ 0 < \abs{\Disc(F)} \le Y\} \le C_2\Bigl(\frac{Y}{\sqrt{Z}} + Z^{3/4}\Bigr), \qquad C_2 := 6160.
\]
\end{proposition}

The term $Y/\sqrt{Z}$ is the expected number of such forms, and the error $Z^{3/4}$ beats slicing, whose error on the shell is of order $Z$, by $Z^{1/4}$. In the proof the Dirichlet parameter is $N := \lceil Z^{1/4}\rceil$: we approximate the critical point $x_\sigma$ of Lemma~\ref{lem:normal} by a fraction $n/m$ with $1 \le m \le N$ and error $\epsilon := n - mx_\sigma$, $\abs{\epsilon} < 1/N$, and use the Taylor coefficients $a_0, a_1, a_2$ of Lemma~\ref{lem:second} at $(n, m)$. This choice is a balance: the quadratic term $s\,m\,\epsilon^2$ of $a_0$ is $O(m)$ only if $N \ge Z^{1/4}$, while the intervals for $a_1$ modulo $m^2$ and for $a_2$ modulo $m^3$ are at least one modulus wide for all $m \le N$ only if $N \le Z^{1/4}$; the gain over slicing is the factor $N \asymp Z^{1/4}$. At this $N$, the hypothesis $q \le Z^{3/4}$ is exactly what keeps the cubic term $q\,\epsilon^3$ of $a_0$ bounded.

\begin{proof}
Put $\delta_* := Y/(2Z^{3/2})$ and $N := \lceil Z^{1/4}\rceil$, so that $Z^{1/4} \le N \le 2Z^{1/4}$; we use the notation of Lemma~\ref{lem:normal}.

We first normalize. For a counted form $F$, Lemma~\ref{lem:normal} gives a sign $\sigma$ with $\abs{\delta_\sigma} \le \abs{\Disc(F)}/(2H(F)^{3/2}) \le \delta_*$. A translation $F(x, y) \mapsto F(x + ky, y)$ changes neither $q$, $H$, $G$, $\Disc$ nor $\delta_\pm$, and replaces $x_\sigma$ by $x_\sigma - k$, so exactly one translate of $F$ has $x_\sigma \in [0, 1)$. Distinct elements of $\M_q$ are not translates of each other. So the number of forms to be counted is at most $\#\mathcal{E}_+ + \#\mathcal{E}_-$, where $\mathcal{E}_\sigma$ is the set of integral forms $F = (q, b, c, d)$ with
\[
  Z \le H(F) < 2Z, \qquad 0 \le x_\sigma < 1, \qquad \abs{\delta_\sigma} \le \delta_*.
\]

Next we choose a rational point near the double root. Fix $\sigma$ and $F \in \mathcal{E}_\sigma$. By Dirichlet's theorem there are coprime integers $n, m$ with $1 \le m \le N$ and $\abs{mx_\sigma - n} < 1/N$; then $0 \le n \le m$, because $0 \le x_\sigma < 1$. Fix such a pair for each $F$, put $\epsilon := n - mx_\sigma$, and let $a_0, a_1, a_2$ be as in Lemma~\ref{lem:second}. Since $\frac nm = x_\sigma + \frac{\epsilon}{m}$, identity~\eqref{eq:normal} and its first two derivatives give
\[
  a_0 = -\delta_\sigma m^3 + \sigma s\,m\,\epsilon^2 + q\,\epsilon^3, \qquad a_1 = 2\sigma s\,m\,\epsilon + 3q\,\epsilon^2, \qquad a_2 = \sigma s\,m + 3q\,\epsilon.
\]
Now $\sqrt{Z} \le s < \sqrt{2Z}$, $\abs{\epsilon} < 1/N \le Z^{-1/4}$ and $q \le Z^{3/4}$, so
\begin{equation}\label{eq:abounds}
  \abs{a_0} \le A_0 := \delta_*m^3 + \sqrt{2}\,m + 1, \qquad \abs{a_1} \le A_1 := 6Z^{1/4}m, \qquad \abs{a_2 - \sigma sm} \le 3\sqrt{Z}.
\end{equation}
In particular $a_2$ lies in an interval of length at most $(\sqrt{2} - 1)\sqrt{Z}\,m + 6\sqrt{Z} \le 7\sqrt{Z}\,m$ that depends only on $\sigma$, $m$ and $Z$.

We now count one coordinate at a time. Fix $\sigma$, $n$ and $m$. By Lemma~\ref{lem:second}\,(b), the forms of $\mathcal{E}_\sigma$ to which this pair $(n, m)$ is attached have distinct triples $(a_0, a_1, a_2)$, and an interval of length $\ell$ contains at most $\ell/\mu + 1$ integers of a given residue class modulo $\mu$. By Lemma~\ref{lem:second}\,(a) and~\eqref{eq:abounds}, the number of these forms is at most
\[
  \Bigl(\frac{2A_0}{m} + 1\Bigr)\Bigl(\frac{2A_1}{m^2} + 1\Bigr)\Bigl(\frac{7\sqrt{Z}\,m}{m^3} + 1\Bigr) \le \bigl(2\delta_*m^2 + 6\bigr)\cdot\frac{14Z^{1/4}}{m}\cdot\frac{11\sqrt{Z}}{m^2} = 154\,\bigl(2\delta_*m^2 + 6\bigr)\frac{Z^{3/4}}{m^3},
\]
where $m \le 2Z^{1/4}$ was used in the forms $1 \le 2Z^{1/4}/m$ and $1 \le 4\sqrt{Z}/m^2$.

Finally we sum over the fractions. For each $m$ there are at most $m + 1 \le 2m$ admissible $n$, hence
\[
  \#\mathcal{E}_\sigma \le \sum_{m=1}^{N}2m\cdot 154\,\bigl(2\delta_*m^2 + 6\bigr)\frac{Z^{3/4}}{m^3} \le 308\,Z^{3/4}\bigl(2\delta_*N + \pi^2\bigr) \le 616\,\frac{Y}{\sqrt{Z}} + 3080\,Z^{3/4}.
\]
Adding the two signs proves the proposition.
\end{proof}

\begin{corollary}[monic cubics between two heights]\label{cor:between}
For real $Y > 0$ and $1 \le Z' < Z''$,
\[
  \#\{f \in \M_1 : Z' \le H(f) < Z'',\ 0 < \abs{\Disc(f)} \le Y\} \le 4C_2\Bigl(\frac{Y}{\sqrt{Z'}} + Z''^{3/4}\Bigr).
\]
\end{corollary}

\begin{proof}
The shells $[2^iZ', 2^{i+1}Z')$ with $i \ge 0$ and $2^iZ' < Z''$ cover $[Z', Z'')$. Apply Proposition~\ref{prop:farey} with $q = 1$ to each of them, and use the bounds
\[
  \sum_{i \ge 0}(2^iZ')^{-1/2} < 4Z'^{-1/2} \qquad\text{and}\qquad \sum_{2^iZ' < Z''}(2^iZ')^{3/4} < 4Z''^{3/4}. \qedhere
\]
\end{proof}

\section{Large moduli: lattice vectors in thin sectors}\label{sec:sectors}

For $q$ beyond the reach of Proposition~\ref{prop:farey} we use the bound~\eqref{eq:TJ}, which counts marked forms order by order. An element $\theta$ of small index in an order $R'$ with $H(\theta)$ large has two conjugates very close to each other, so its projection to the trace-zero plane lies in a thin sector around a line where two coordinates agree. The following lemma counts primitive lattice vectors in such a sector.

\begin{lemma}[sector lemma]\label{lem:sector}
Let $\Lambda$ be a lattice of covolume $V$ in a Euclidean plane, and let $v_1, \dots, v_n \in \Lambda$ be pairwise non-parallel vectors with $\norm{v_i} \le \rho$ whose polar angles satisfy $\psi_1 < \dots < \psi_n \le \psi_1 + \omega$, where $\omega \le \pi$. Then $n \le 1 + \omega\rho^2/V$.
\end{lemma}

\begin{proof}
For consecutive vectors $0 < \psi_{i+1} - \psi_i < \pi$, so $v_i, v_{i+1}$ span a sublattice of $\Lambda$ and $V \le \norm{v_i}\norm{v_{i+1}}\sin(\psi_{i+1} - \psi_i) \le \rho^2(\psi_{i+1} - \psi_i)$. Summing gives $(n - 1)V \le \omega\rho^2$.
\end{proof}

For an order $R'$ in a cubic field $K$ with embeddings $\sigma_1, \sigma_2, \sigma_3$ and $\alpha \in R'$, write $\alpha_i := \sigma_i(\alpha)$. On $K_\R := K \otimes_\Q \R$ take the inner product $\langle x, y\rangle := \sum_i\sigma_i(x)\overline{\sigma_i(y)}$, let $\pi(x) := x - \frac13\Tr x$ be the orthogonal projection onto the plane $1^\perp$, and put $T_2(\alpha) := \norm{\pi\alpha}^2$.

\begin{lemma}[the trace-zero plane]\label{lem:plane}
Let $R'$ be an order in a cubic field $K$ with $D' := \Disc(R')$, and let $\alpha \in R' \setminus \Z$.
\begin{enumerate}
\item The set $\Lambda := \pi(R') \cong R'/\Z$ is a lattice of covolume $V = \sqrt{\abs{D'}/3}$ in $1^\perp$, and distinct classes $\pm\bar\alpha$ of primitive elements of $R'/\Z$ give pairwise non-parallel vectors $\pi\alpha$.
\item If $D' > 0$, then $T_2(\alpha) = \frac23H(\alpha)$, and the distance from $\pi\alpha$ to the root line $L_{ij} := \{x \in 1^\perp : x_i = x_j\}$ is $\abs{\alpha_i - \alpha_j}/\sqrt{2}$.
\item If $D' < 0$, let $\sigma_1$ be real and $\sigma_3 = \overline{\sigma_2}$, and put $a := \alpha_1 - \operatorname{Re}\alpha_2$ and $\beta := \operatorname{Im}\alpha_2$. Then $\pi\alpha = a\,e + \beta\,e'$ for fixed orthogonal vectors $e, e' \in 1^\perp$ with $\norm{e}^2 = \frac23$ and $\norm{e'}^2 = 2$, and
\[
  \begin{gathered}
  H(\alpha) = a^2 - 3\beta^2, \qquad \abs{\Delta(\alpha)}^{1/2} = 2\abs{\beta}(a^2 + \beta^2),\\
  T_2(\alpha) = \tfrac23a^2 + 2\beta^2 = \tfrac23H(\alpha) + 4\beta^2.
  \end{gathered}
\]
\item In both cases $\abs{H(\alpha)} \le \frac32T_2(\alpha)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), $R' \cap \Q = \Z$, so $R'$ has a basis $1, \omega_2, \omega_3$ and $\ker(\pi|_{R'}) = \Z$. The Gram matrix of this basis is $MM^*$ with $M = (\sigma_k(\omega_i))$, of determinant $\abs{\det M}^2 = \abs{D'}$. Replacing $\omega_j$ by $\pi\omega_j$ keeps the Gram determinant and, since $\langle x, 1\rangle = \Tr x$, makes the Gram matrix $\operatorname{diag}(3, \operatorname{Gram}(\pi\omega_2, \pi\omega_3))$; so $3V^2 = \abs{D'}$. Two parallel primitive vectors of a rank-$2$ lattice differ by a sign.

For~(b), $\norm{\pi\alpha}^2 = \sum_i\alpha_i^2 - \frac13(\sum_i\alpha_i)^2 = \frac13\sum_{i<j}(\alpha_i - \alpha_j)^2$, and the unit normal of $L_{ij}$ in $1^\perp$ is $(e_i - e_j)/\sqrt{2}$.

For~(c), in $K_\R \cong \R \times \mathbb{C}$ (via $\sigma_1, \sigma_2$) the inner product is $x_1y_1 + 2\operatorname{Re}(x_2\bar y_2)$; the mean of the conjugates is $\alpha_1 - \frac23a$, so $\pi\alpha = (\frac23a, -\frac13a + i\beta) = a\,e + \beta\,e'$ with $e := (\frac23, -\frac13)$ and $e' := (0, i)$. The differences of conjugates are $a - i\beta$, $a + i\beta$ and $2i\beta$, which gives $H$ and $\Delta$.

For~(d), $\frac32T_2 = H$ if $D' > 0$, and $\frac32T_2 = a^2 + 3\beta^2 \ge \abs{a^2 - 3\beta^2}$ if $D' < 0$.
\end{proof}

In the totally real case each of the three root lines carries one thin sector. In the complex case there is a single real direction $e$, where $\beta = 0$; there $H = a^2 - 3\beta^2$ alone does not control the term $4\beta^2$ in $T_2 = \frac23H + 4\beta^2$, and the hypothesis $Z^3 \ge M^2\abs{D'}$ is what forces $\beta^2 \le Z$. Accordingly Proposition~\ref{prop:tails} splits at $Z = X^{1/3}$: above it $Z^3 \ge X \ge M^2\abs{D'}$ holds uniformly and the sector bounds apply, and below it the full-disk bound of Proposition~\ref{prop:oneorder}\,(c) suffices.

\begin{proposition}[primitive elements of one order]\label{prop:oneorder}
Let $R'$ be an order in a cubic field with $D' := \Disc(R')$. For $M \ge 1$ and $Z > 0$ let $\mathcal{S}$ be the set of classes $\pm\bar\theta$ of primitive $\bar\theta \in R'/\Z$ with $\ind(\theta) < 2M$ and $Z \le H(\theta) < 2Z$.
\begin{enumerate}
\item If $D' > 0$, then $\#\mathcal{S} \le 3 + 42M/\sqrt{Z}$.
\item If $D' < 0$ and $Z^3 \ge M^2\abs{D'}$, then $\#\mathcal{S} \le 1 + 32M/\sqrt{Z}$.
\item For either sign and every $T > 0$, the number of classes $\pm\bar\theta$ of primitive elements with $T_2(\theta) \le T$ is at most $1 + \pi\sqrt{3}\,T/\sqrt{\abs{D'}}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Recall that $\abs{\prod_{i<j}(\theta_i - \theta_j)} = \ind(\theta)\abs{D'}^{1/2}$ and $V = \sqrt{\abs{D'}/3}$. Part~(c) follows from Lemma~\ref{lem:sector} with $\omega = \pi$ and $\rho^2 = T$, choosing representatives with polar angle in $[0, \pi)$ and using Lemma~\ref{lem:plane}\,(a).

For~(a), let $\pm\bar\theta \in \mathcal{S}$, and let $g_1 \le g_2$ be the gaps between consecutive conjugates of $\theta$ on the real line, so that the three differences are $g_1$, $g_2$, $g_1 + g_2$. Then $H = g_1^2 + g_1g_2 + g_2^2 \ge 3g_1^2$, so $g_2(g_1 + g_2) = H - g_1^2 \ge \frac23H$, and from $g_1g_2(g_1 + g_2) = \ind(\theta)\sqrt{D'}$ we get $g_1 \le 3\ind(\theta)\sqrt{D'}/(2H)$. Let $L$ be the root line of the pair of conjugates at distance $g_1$. By Lemma~\ref{lem:plane}\,(b), $\norm{\pi\theta}^2 = \frac23H$, and the angle $\psi \in [0, \frac{\pi}{2}]$ between $\pi\theta$ and $L$ satisfies $\sin\psi = \sqrt{3}\,g_1/(2\sqrt{H}) \le \frac12$. Hence $\cos\psi \ge \frac{\sqrt{3}}{2}$ and
\[
  \psi \le \tan\psi \le \frac{g_1}{\sqrt{H}} \le \frac{3\ind(\theta)\sqrt{D'}}{2H^{3/2}} < \psi_* := \frac{3M\sqrt{D'}}{Z^{3/2}}.
\]
Consider the classes attached to a fixed root line $L$, represented by vectors with positive component along a fixed direction of $L$. Their polar angles, measured from that direction, lie in $[-\psi_0, \psi_0]$ with $\psi_0 := \min(\psi_*, \frac{\pi}{6})$, and their norms satisfy $\norm{\pi\theta}^2 < \frac43Z$. By Lemma~\ref{lem:sector} with $\omega = 2\psi_0$ there are at most $1 + 2\psi_*\cdot\frac43Z\cdot\sqrt{3}/\sqrt{D'} = 1 + 8\sqrt{3}\,M/\sqrt{Z}$ of them. There are three root lines, and $24\sqrt{3} < 42$.

For~(b), use Lemma~\ref{lem:plane}\,(c). For $\pm\bar\theta \in \mathcal{S}$ we have $a^2 = H + 3\beta^2 \ge Z$, so $\abs{\beta} \le \ind(\theta)\sqrt{\abs{D'}}/(2a^2) < M\sqrt{\abs{D'}}/Z$. Hence $\beta^2 < M^2\abs{D'}/Z^2 \le Z$ and $T_2(\theta) = \frac23H + 4\beta^2 < \frac{16}{3}Z$. Take the representative with $a > 0$; its polar angle $\psi$ measured from $e$ satisfies $\abs{\psi} < \frac{\pi}{2}$ and
\[
  \abs{\psi} \le \abs{\tan\psi} = \frac{\sqrt{3}\,\abs{\beta}}{a} \le \frac{\sqrt{3}\ind(\theta)\sqrt{\abs{D'}}}{2a^3} < \psi_* := \frac{\sqrt{3}\,M\sqrt{\abs{D'}}}{Z^{3/2}}.
\]
Lemma~\ref{lem:sector} with $\omega = \min(2\psi_*, \pi)$ and $\rho^2 = \frac{16}{3}Z$ gives $\#\mathcal{S} \le 1 + 2\psi_*\cdot\frac{16}{3}Z\cdot\sqrt{3}/\sqrt{\abs{D'}} = 1 + 32M/\sqrt{Z}$.
\end{proof}

\begin{proposition}[sieve tails]\label{prop:tails}
Let $X \ge 2$, $M \ge 1$, and let $C_D$ be the constant of~\ref{I:Dav}.
\begin{enumerate}
\item If $Z \ge X^{1/3}$, then $T_{[Z, 2Z)}(M) \le 2C_D(X/M^2)(3 + 42M/\sqrt{Z})$.
\item We have $T_{(-\infty, X^{1/3})}(M) \le 2C_DX/M^2 + 70C_DX^{5/6}/M$.
\end{enumerate}
Thus, with $C_1 := 84C_D$, $T_J(M) \le C_1(X/M^2 + X/(M\sqrt{Z}))$ both for $J = [Z, 2Z)$ with $Z \ge X^{1/3}$ and for $J = (-\infty, X^{1/3})$ with $Z := X^{1/3}$.
\end{proposition}

\begin{proof}
In~\eqref{eq:TJ} there are at most $C_DX/M^2$ orders, each with $\abs{D'} \le X/M^2$. For~(a), by Proposition~\ref{prop:oneorder}\,(a),(b) each order contributes at most $3 + 42M/\sqrt{Z}$ classes; when $D' < 0$ the hypothesis of~(b) holds because $M^2\abs{D'} \le X \le Z^3$.

For~(b), let $\theta$ be counted in~\eqref{eq:TJ} with $H(\theta) < X^{1/3}$. If $D' > 0$ then $T_2(\theta) = \frac23H(\theta) < \frac23X^{1/3}$. If $D' < 0$, then $2\abs{\beta}^3 \le \abs{\Delta(\theta)}^{1/2} \le X^{1/2}$ gives $4\beta^2 \le 4^{2/3}X^{1/3}$, so $T_2(\theta) < 3.2X^{1/3}$. By Proposition~\ref{prop:oneorder}\,(c) each order contributes at most $1 + 17.5X^{1/3}\abs{D'}^{-1/2}$ classes. If $N(t) \le C_Dt$ denotes the number of orders with $\abs{D'} \le t$, partial summation gives $\sum_{\abs{D'} \le Y}\abs{D'}^{-1/2} = N(Y)Y^{-1/2} + \frac12\int_1^YN(t)t^{-3/2}\,dt \le 2C_DY^{1/2}$. With $Y = X/M^2$ the total is at most $2(C_DY + 35C_DX^{1/3}Y^{1/2})$.
\end{proof}

\section{The bulk}\label{sec:bulk}

\begin{lemma}[reducible cubics]\label{lem:reducible}
For $X \ge 2$ we have $\#\{f \in \M_1 \text{ reducible} : 0 < \abs{\Disc(f)} \le X\} \ll X^{1/2}\log X$.
\end{lemma}

\begin{proof}
Such an $f$ has an integer root $r$, and $f(t + r) = t(t^2 + At + B)$ with $A = 3r + b_1$ and $\Disc(f) = B^2(A^2 - 4B)$; the pair $(A, B)$ determines $r = \lfloor A/3\rfloor$, $b_1$ and $f$. So it suffices to count $(A, B) \in \Z^2$ with $0 < B^2\abs{A^2 - 4B} \le X$, where $1 \le \abs{B} \le X^{1/2}$. If $B < 0$, or if $B > 0$ and $4B^3 \le X$, then $A^2 \le 2X/B^2$, which allows at most $2\sqrt{2}X^{1/2}/\abs{B} + 1$ values of $A$; these sum to $\ll X^{1/2}\log X$. If $B > 0$ and $4B^3 > X$, then $\abs{A}$ lies in an interval of length at most $XB^{-5/2}$ around $2\sqrt{B}$, which allows at most $2XB^{-5/2} + 2$ values of $A$; these sum over $(X/4)^{1/3} < B \le X^{1/2}$ to $\ll X^{1/2}$.
\end{proof}

The three counting methods are now combined on dyadic shells of $H$. On a shell $H \in [Z, 2Z)$, slicing handles $q \le Q := X^{1/2}Z^{-3/4}$, the Farey count handles $Q < q \le Q' := X^{1/3}Z^{-1/4}$, and the order count handles $q > Q'$. The level $Q$ balances the slicing error $QZ$ against the Farey main term $X/(Q\sqrt{Z})$, and $Q'$ balances the Farey error $Q'Z^{3/4}$ against the order count $X/Q'^2$. The resulting cost per shell is $X^{1/2}Z^{1/4} + X^{1/3}Z^{1/2}$, up to the order-count term $X^{2/3}Z^{-1/4} \le X^{7/12}$ and logarithmic terms; both main terms reach $X^{2/3}$ exactly at the cusp $Z \asymp X^{2/3}$.

\begin{theorem}[maximal cubics in the bulk]\label{thm:bulk}
For each sign and $X \ge 2$, the set $\cP$ of Section~\ref{sec:sieve} satisfies $\bigl\lvert\frac12\#\cP - c^{\pm}X^{5/6}\bigr\rvert \ll X^{2/3}$.
\end{theorem}

\begin{proof}
For $X$ below any fixed bound both terms are $O(1)$, by the bounds for $H$ and $G$ on $\cP$ in Section~\ref{sec:sieve}; so let $X \ge 2^{12}$. Put $Z_0 := X^{1/3}$, so that $Z_1 = \frac14X^{2/3} \ge 4Z_0$; let $n \ge 1$ be minimal with $2^nZ_0 \ge Z_1$, so that $n \ll \log X$, and decompose $(-\infty, Z_1)$ into the pieces
\[
  J_0 := (-\infty, Z_0), \qquad J_j := \bigl[2^{j-1}Z_0, \min(2^jZ_0, Z_1)\bigr) \quad (1 \le j \le n).
\]
Set $Z(J_0) := Z_0$ and $Z(J_j) := 2^{j-1}Z_0$, so that $Z_0 \le Z(J_j) < Z_1$ and $J_j \subset [Z(J_j), 2Z(J_j))$ for $j \ge 1$. For a piece $J = J_j$ with $Z = Z(J)$ put
\[
  Q_J := X^{1/2}Z^{-3/4}, \qquad Q_J' := X^{1/3}Z^{-1/4}, \qquad\text{so that}\qquad 1 < Q_J \le Q_J' \le Z^{3/4};
\]
the first inequality is $Z < X^{2/3}$, and the second and third are both equivalent to $Z \ge X^{1/3}$. For $J_0$ both levels equal $X^{1/4}$. There are no $f$ with $0 < \pm\Disc(f) \le X$ and $H(f) < -H_0$, where $H_0 = (27X/4)^{1/3} < 1.9Z_0$, and $\varphi$ vanishes there, so in~\eqref{eq:SJ} we may replace $J_0$ by $[-H_0, Z_0)$. Hence for every piece $J$, with $Z = Z(J)$, by~\eqref{eq:phi} and $3V_{\pm} < 2$,
\[
  \abs{J} \le 3Z, \qquad \Phi_J \le X^{1/2}, \qquad \int_J\varphi \le 2XZ^{-1/2}.
\]

We first sieve one piece. Let $A_J^*$ be the number of irreducible $f \in \M_1$ with $H(f) \in J$, $0 < \pm\Disc(f) \le X$ and $d(f) = 1$. For $f \in \M_1$ with $\Disc(f) \ne 0$ the integer $d(f)$ is squarefree and $\mathbf{1}_{d(f) = 1} = \sum_{q \mid d(f)}\mu(q)$, and the tail $\sum_{q \mid d(f),\ q > Q_J}\mu(q)$ is bounded in absolute value by $\#\{q \mid d(f) : q > Q_J\}$. Let $\mathrm{Red}_J$ be the sum of $\tau(d(f))$ over the reducible $f \in \M_1$ with $H(f) \in J$ and $0 < \pm\Disc(f) \le X$, and let all sums over $q$ below run over squarefree integers. Summing over $f$ in the piece, separating the reducible $f$, and splitting the divisors $q > Q_J$ into $Q_J < q \le Q_J'$ and the dyadic blocks $[2^kQ_J', 2^{k+1}Q_J')$, $k \ge 0$, we get
\begin{equation}\label{eq:sieve}
  \Bigl\lvert A_J^* - \sum_{q \le Q_J}\mu(q)S_J(q)\Bigr\rvert \le \sum_{Q_J < q \le Q_J'}S_J(q) + \sum_{k \ge 0}T_J(2^kQ_J') + \mathrm{Red}_J.
\end{equation}

For small moduli we use slicing. By~\eqref{eq:SJ} and $\abs{\sum_{q \le Q}\mu(q)q^{-2} - 6/\pi^2} \le 2/Q$,
\[
  \begin{aligned}
  \Bigl\lvert\sum_{q \le Q_J}\mu(q)S_J(q) - \frac{6}{\pi^2}\int_J\varphi\Bigr\rvert &\le \frac{2}{Q_J}\int_J\varphi + \sum_{q \le Q_J}\Bigl(2\abs{J} + 6q + \frac{6\Phi_J}{q}\Bigr)\\
  &\le \frac{4X}{Q_J\sqrt{Z}} + 6Q_JZ + 6Q_J^2 + 6X^{1/2}(1 + \log X).
  \end{aligned}
\]

For medium moduli we use the Farey count; let $j \ge 1$, since for $J_0$ this range is empty. For $q \le Q_J' \le Z^{3/4}$ the count $S_J(q) = \#\M_q(X; J)$ is at most the number of $F \in \M_q$ with $Z \le H(F) < 2Z$ and $0 < \abs{\Disc(F)} \le X/q^2$. Proposition~\ref{prop:farey} with $Y = X/q^2$ gives
\[
  \sum_{Q_J < q \le Q_J'}S_J(q) \le C_2\sum_{q > Q_J}\frac{X}{q^2\sqrt{Z}} + C_2\,Q_J'Z^{3/4} \le \frac{2C_2X}{Q_J\sqrt{Z}} + C_2\,Q_J'Z^{3/4}.
\]

For large moduli we use the order count: by Proposition~\ref{prop:tails}, and $T_J \le T_{[Z, 2Z)}$ for $j \ge 1$,
\[
  \sum_{k \ge 0}T_J(2^kQ_J') \le C_1\Bigl(\frac43XQ_J'^{-2} + \frac{2X}{Q_J'\sqrt{Z}}\Bigr).
\]

The choice $Q_J = X^{1/2}Z^{-3/4}$ gives $Q_JZ = X/(Q_J\sqrt{Z}) = X^{1/2}Z^{1/4}$, and $Q_J^2 \le Q_JZ$ since $Q_J \le Z^{3/4}$; the choice $Q_J' = X^{1/3}Z^{-1/4}$ gives $Q_J'Z^{3/4} = XQ_J'^{-2} = X^{1/3}Z^{1/2}$ and $X/(Q_J'\sqrt{Z}) = X^{2/3}Z^{-1/4}$. Altogether, with $Z = Z(J)$,
\begin{equation}
  \Bigl\lvert A_J^* - \frac{6}{\pi^2}\int_J\varphi\Bigr\rvert \ll X^{1/2}Z^{1/4} + X^{1/3}Z^{1/2} + X^{2/3}Z^{-1/4} + X^{1/2}\log X + \mathrm{Red}_J.
\end{equation}

It remains to sum over the pieces. The values $Z(J_j)$ are $Z_0, Z_0, 2Z_0, \dots, 2^{n-1}Z_0 < Z_1$, so $\sum_jZ(J_j)^{1/4} \ll X^{1/6}$, $\sum_jZ(J_j)^{1/2} \ll X^{1/3}$ and $\sum_jZ(J_j)^{-1/4} \ll X^{-1/12}$, while the term $X^{1/2}\log X$ occurs $n + 1 \ll \log X$ times. By Lemma~\ref{lem:conductor}\,(b), $d(f) \le X^{1/2}$, so $\tau(d(f)) \ll X^{1/12}$ by the divisor bound, and $\sum_j\mathrm{Red}_{J_j} \ll X^{7/12}\log X$ by Lemma~\ref{lem:reducible}. By~\eqref{eq:phi}, $\sum_j\int_{J_j}\varphi = 3V_{\pm}X^{5/6} - \int_{Z_1}^\infty\varphi$ with $0 \le \int_{Z_1}^\infty\varphi \le 2XZ_1^{-1/2} = 4X^{2/3}$. Since the pieces partition $(-\infty, Z_1)$, we get $\#\cP = \sum_jA_{J_j}^* = \frac{18}{\pi^2}V_{\pm}X^{5/6} + O(X^{2/3})$, and $\frac{9}{\pi^2}V_{\pm} = c^{\pm}$.
\end{proof}

\section{Several monogenizers and the proof of Theorem~\ref{thm:B}}\label{sec:multi}

Two monogenizers of the same field are related by a point at which the index form of the first takes the value $\pm1$. The next lemma makes this precise in coordinates adapted to the first monogenizer.

\begin{lemma}[a second monogenizer in the coordinates of the first]\label{lem:second-mono}
Let $\OK = \Z[\theta_1]$, let $f_1 = t^3 + b_1t^2 + b_2t + b_3$ be the minimal polynomial of $\theta_1$, and $F_1 := (1, b_1, b_2, b_3)$, so that $F_1(u, y) = \prod_l(u - \theta_{1,l}\,y)$. For $\theta_2 = k + x\theta_1 + y\theta_1^2$ with $k, x, y \in \Z$ put $u := x - b_1y$.
\begin{enumerate}
\item For $\{i, j, l\} = \{1, 2, 3\}$ we have $\theta_{2,i} - \theta_{2,j} = (\theta_{1,i} - \theta_{1,j})(u - \theta_{1,l}\,y)$. Hence $\ind(\theta_2) = \abs{F_1(u, y)}$ for $\theta_2 \notin \Z$, and $H(\theta_2) = \cH_{F_1}(u, y)$, with $\cH$ the Hessian of Lemma~\ref{lem:second}\,(c).
\item We have $\abs{y}\sqrt{\abs{\Disc(K)}/3} = \Area(\pi\theta_1, \pi\theta_2) \le \norm{\pi\theta_1}\,\norm{\pi\theta_2}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), $\theta_{2,i} - \theta_{2,j} = (\theta_{1,i} - \theta_{1,j})(x + y(\theta_{1,i} + \theta_{1,j}))$ and $\theta_{1,i} + \theta_{1,j} = -b_1 - \theta_{1,l}$. Taking the product over the three pairs gives $\Delta(\theta_2) = F_1(u, y)^2\Delta(\theta_1)$ with $\Delta(\theta_1) = \Disc(K)$. Also $H(\theta_2) = \frac12\sum(\theta_{1,i} - \theta_{1,j})^2(u - \theta_{1,l}\,y)^2$ is a quadratic form in $(u, y)$ whose coefficients are symmetric functions of the conjugates of $\theta_1$; expressing them through $b_1, b_2, b_3$ gives $(b_1^2 - 3b_2)u^2 + (b_1b_2 - 9b_3)uy + (b_2^2 - 3b_1b_3)y^2 = \cH_{F_1}(u, y)$.

For~(b), $(\bar\theta_1, \overline{\theta_1^2})$ is a basis of $\OK/\Z$ in which $\bar\theta_2 = (x, y)$, so by Lemma~\ref{lem:plane}\,(a) the parallelogram spanned by $\pi\theta_1$ and $\pi\theta_2$ has area $\abs{y}$ times the covolume; then apply Hadamard's inequality.
\end{proof}

\begin{theorem}[several monogenizers in the bulk]\label{thm:multi}
For each sign and $X \ge 2$,
\[
  \sum_K\max\bigl(m_X(K) - 1, 0\bigr) \ll X^{2/3},
\]
the sum running over the cubic fields $K$ with $0 < \pm\Disc(K) \le X$.
\end{theorem}

\begin{proof}
We localize to dyadic ranges $\abs{\Disc(K)} \asymp D_0$ and split monogenizers at $T_2 = 4D_0^{2/3}$, relative to the field's own discriminant rather than to $X$: by Lemma~\ref{lem:second-mono}\,(b), the coordinate $y$ of a second monogenizer is bounded by $\norm{\pi\theta_1}\norm{\pi\theta_2}/\sqrt{D_0/3}$, which is useless for $D_0$ much smaller than $X$ if the split is made at $X^{2/3}$.

We use $T_2$ rather than $H$ because $T_2$ is what Hadamard's inequality controls; long monogenizers still have $H > D_0^{2/3}$ (proved two paragraphs below), so they lie in the local cusp, and short pairs have $\abs{y} \ll D_0^{1/6}$.

For $f \in \cG(K)$ with a root $\theta_f \in \OK$, the numbers $T_2(\theta_f)$ and $H(\theta_f) = H(f)$ do not depend on the choice of the root and agree for $f$ and $\iota(f)$. Fix $D_0 \ge 1$ and consider the fields $K$ of the sum with $D_0 \le \abs{\Disc(K)} < 2D_0$. Call $f \in \cG(K) \cap \cP$ \emph{long} if $T_2(\theta_f) \ge 4D_0^{2/3}$ and \emph{short} otherwise; both notions are $\iota$-invariant. If $\cG(K) \cap \cP$ consists of $l$ long and $s$ short $\iota$-orbits, then $\max(m_X(K) - 1, 0) \le l + \max(s - 1, 0)$.

Long orbits lie in the cusp of the region of discriminant at most $2D_0$, where the Farey count applies. Indeed, a long $f$ has $H(f) > D_0^{2/3}$: if $\Disc(K) > 0$ then $H = \frac32T_2$, and if $\Disc(K) < 0$, Lemma~\ref{lem:plane}\,(c) with $\ind(\theta_f) = 1$ gives $2\abs{\beta}^3 \le \abs{\Disc(K)}^{1/2} < (2D_0)^{1/2}$, so $H = \frac32T_2 - 6\beta^2 > 6D_0^{2/3} - 6(D_0/2)^{1/3} > D_0^{2/3}$.

Hence the long polynomials of all fields of the range are distinct elements of $\{f \in \M_1 : 0 < \abs{\Disc(f)} < 2D_0,\ D_0^{2/3} < H(f) < Z_1\}$. This set is empty unless $D_0^{2/3} < Z_1$, and then Corollary~\ref{cor:between} (with $Y = 2D_0$, $Z' = D_0^{2/3}$, $Z'' = Z_1$) bounds it by $4C_2(2D_0^{2/3} + Z_1^{3/4}) \ll D_0^{2/3} + X^{1/2}$.

For short orbits we turn a pair of monogenizers into an integer point of a hyperbolic box, using the second-point coordinates $(a, b) = (a_2, a_1)$ of Lemma~\ref{lem:second}, which treat the two monogenizers symmetrically. In each field of the range with $s \ge 2$, fix one short orbit, a member $f_1 = t^3 + b_1t^2 + b_2t + b_3$ of it and a root $\theta_1 \in \OK$ of $f_1$; from each of the other $s - 1$ short orbits take a member $f_2$ and a root $\theta_2 \in \OK$. We show that the number of pairs $(f_1, \{f_2, \iota f_2\})$ so obtained, over all fields of the range, is $\ll D_0^{2/3}$.

Write $\theta_2 = k + x\theta_1 + y\theta_1^2$ and $u := x - b_1y$ as in Lemma~\ref{lem:second-mono}. By Lemma~\ref{lem:second-mono}\,(b), $\abs{y} < 4D_0^{2/3}/\sqrt{D_0/3} = 4\sqrt{3}\,D_0^{1/6}$. If $y = 0$, then $\ind(\theta_2) = \abs{x}^3 = 1$ and $\theta_2 = k \pm \theta_1$, so $f_2 \in \{f_1, \iota f_1\}$, which is excluded. Replacing $f_2$ by $\iota f_2$ and $\theta_2$ by $k' - \theta_2$ for a suitable $k' \in \Z$ changes the signs of $x$ and $y$, so we may assume $y \ge 1$. By Lemma~\ref{lem:second-mono}\,(a), $F_1(u, y) = \epsilon \in \{\pm1\}$, so $\gcd(u, y) = 1$ and Lemma~\ref{lem:second} applies to $F_1$ at the point $(n, m) = (u, y)$, with $q = 1$ and $a_0 = \epsilon$. Write $a := a_2 = 3u + b_1y$ and $b := a_1 = \partial_uF_1(u, y)$. By Lemma~\ref{lem:second}\,(c) and Lemma~\ref{lem:second-mono}\,(a),
\begin{equation}\label{eq:ab}
  \begin{gathered}
  a^2 - 3b = y^2H(\theta_1), \qquad b^2 - 3\epsilon a = y^2H(\theta_2),\\
  a^2b^2 - 4\epsilon a^3 - 4b^3 + 18\epsilon ab - 27 = y^6\Disc(K).
  \end{gathered}
\end{equation}

The first two identities put $(a, b)$ in a box. By Lemma~\ref{lem:plane}\,(d), $\abs{H(\theta_i)} < 6D_0^{2/3}$, so $A := \max(\abs{a}, \abs{b})$ satisfies $A^2 \le 3A + 6y^2D_0^{2/3}$, whence
\[
  \abs{a}, \abs{b} \le 3 + \sqrt{6}\,y\,D_0^{1/3} < A_y := 6\,y\,D_0^{1/3}.
\]
The third identity puts $(a, b)$ under a hyperbola: $\abs{ab} < B_y := 60\,y^3D_0^{1/2}$. Indeed, let $A' := \min(\abs{a}, \abs{b})$, so that $\abs{ab} = AA'$. If $A' < 4\sqrt{A}$, then
\[
  \abs{ab} < 4A^{3/2} < 4\cdot 6^{3/2}y^{3/2}D_0^{1/2} < B_y.
\] If $A' \ge 4\sqrt{A}$, then $4\abs{a}^3 + 4\abs{b}^3 \le 8A^3 \le \frac12(ab)^2$, and the third identity in~\eqref{eq:ab}, with $\abs{\Disc(K)} < 2D_0$, gives $\frac12(ab)^2 \le 2y^6D_0 + 18\abs{ab} + 27$; hence $\abs{ab} \le 18 + \sqrt{4y^6D_0 + 378} < B_y$.

We now count the tuples $(b_1, \epsilon, y, a, b)$. Such a tuple determines $u = (a - b_1y)/3$ and then, by Lemma~\ref{lem:second}\,(b), $b_2$ and $b_3$. Hence it determines $f_1$ and $K$, and also the class of $\theta_2 \equiv (u + b_1y)\theta_1 + y\theta_1^2$ modulo $\Z$ up to conjugation, hence the orbit $\{f_2, \iota f_2\}$.

Fix $(b_1, \epsilon, y)$. Given $a$, the integer $u$ is determined, and by the last clause of Lemma~\ref{lem:second}\,(a) (with $(q, n, m) = (1, u, y)$ and $a_0 = \epsilon$), $b$ lies in one residue class modulo $y^3$. Moreover $\abs{b} \le L_a := \min(A_y, B_y/\abs{a})$ if $a \ne 0$, and $\abs{b} \le A_y$ if $a = 0$, so $b$ takes at most $2L_a/y^3 + 1$ values. Writing $\log^+ := \max(\log, 0)$, we have $\sum_{1 \le a \le A_y}\min(A_y, B_y/a) \le B_y(2 + \log^+(A_y^2/B_y))$. As $A_y^2/B_y < D_0^{1/6}/y$, the number of pairs $(a, b)$ is at most
\[
  (2A_y + 1) + \frac{2A_y}{y^3} + \frac{4B_y}{y^3}\Bigl(2 + \log^+\frac{A_y^2}{B_y}\Bigr) \ll y\,D_0^{1/3} + D_0^{1/2}\Bigl(1 + \log^+\frac{D_0^{1/6}}{y}\Bigr).
\]
We sum over the six pairs $(b_1, \epsilon)$ and over $1 \le y < 4\sqrt{3}\,D_0^{1/6}$. Using $\sum_{1 \le y \le Y_1}\log(Y_1/y) \le Y_1$ for $Y_1 := D_0^{1/6}$, we find that the number of tuples is $\ll D_0^{2/3}$.

So each dyadic range contributes $\ll D_0^{2/3} + X^{1/2}$. The ranges with $D_0 = 2^i \le X$ contain all fields of the sum, there are $\ll \log X$ of them, and $\sum_{2^i \le X}2^{2i/3} \ll X^{2/3}$. Hence the sum is $\ll X^{2/3} + X^{1/2}\log X \ll X^{2/3}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
For~(a), the decomposition~\eqref{eq:decomp}, Theorem~\ref{thm:bulk} and Theorem~\ref{thm:multi} give
\[
  N_{\mon}^{\pm}(X) - N_\sharp^{\pm}(X) = \tfrac12\#\cP - \sum_K\max\bigl(m_X(K) - 1, 0\bigr) = c^{\pm}X^{5/6} + O(X^{2/3}).
\]
None of these three results uses Section~\ref{sec:cusp}, Corollary~\ref{cor:marked} or Theorem~\ref{thm:A}; in~\eqref{eq:decomp}, $\cC(X)$ occurs only in the bound for $N_\sharp^{\pm}$. So~\ref{I:abc} and~\ref{I:CK} do not enter. For~(b), the first inequality is part of~\eqref{eq:decomp} and the second is Corollary~\ref{cor:cusp}. The closed forms~\eqref{eq:closed} are computed in Section~\ref{sec:constants}.
\end{proof}

\section{The constants}\label{sec:constants}

Put $u_0 := 2^{-2/3}$ and $\kappa := \frac{2}{9\sqrt{3}\cdot 2^{2/3}}$. Integrating the $v$-length of $\{0 < \pm(4u^3 - 27v^2) \le 1\}$ over $u$ and substituting $w = \pm4u^3$, we get
\[
  \begin{aligned}
  V_+ &= \frac{2}{\sqrt{27}}\Bigl[\int_0^{u_0}2u^{3/2}\,du + \int_{u_0}^\infty\bigl(2u^{3/2} - \sqrt{4u^3 - 1}\bigr)\,du\Bigr]\\
  &= \kappa\Bigl[\frac65 + \int_1^\infty\bigl(w^{1/2} - (w - 1)^{1/2}\bigr)w^{-2/3}\,dw\Bigr]
  \end{aligned}
\]
and
\[
  V_- = \frac{2}{\sqrt{27}}\Bigl[\int_{-u_0}^0\sqrt{1 + 4u^3}\,du + \int_0^\infty\bigl(\sqrt{4u^3 + 1} - 2u^{3/2}\bigr)\,du\Bigr] = \kappa\,(J_1 + K_2),
\]
with $J_1 := \int_0^1w^{-2/3}(1 - w)^{1/2}\,dw = B(\frac13, \frac32)$ and $K_2 := \int_0^\infty((w + 1)^{1/2} - w^{1/2})w^{-2/3}\,dw$. With $w = 1/t$ the integral in $V_+$ becomes $\int_0^1t^{-11/6}(1 - (1 - t)^{1/2})\,dt = -\frac65 + \frac35B(\frac16, \frac12)$, after an integration by parts; so $V_+ = \frac35\kappa\,B(\frac16, \frac12) = \frac35\kappa\,\sqrt{\pi}\,\Gamma(1/6)/\Gamma(2/3)$, which is~\eqref{eq:closed}. Writing $(w + 1)^{1/2} - w^{1/2} = \frac12\int_0^1(w + \tau)^{-1/2}\,d\tau$ and substituting $w = \tau x$ gives
\[
  K_2 = \frac12\int_0^1\tau^{-1/6}\,d\tau\int_0^\infty x^{-2/3}(1 + x)^{-1/2}\,dx = \frac35B\bigl(\tfrac13, \tfrac16\bigr).
\]
Using $\Gamma(\frac32) = \frac{\sqrt{\pi}}{2}$, $\Gamma(\frac{11}{6}) = \frac56\Gamma(\frac56)$, $\Gamma(\frac13)\Gamma(\frac23) = \frac{2\pi}{\sqrt{3}}$ and $\Gamma(\frac16)\Gamma(\frac56) = 2\pi$, we find $J_1 = \frac{\sqrt{3}}{5}\sqrt{\pi}\,\Gamma(1/6)/\Gamma(2/3)$ and $K_2 = \frac{2\sqrt{3}}{5}\sqrt{\pi}\,\Gamma(1/6)/\Gamma(2/3)$, so $V_- = \sqrt{3}\,V_+$. Numerically $V_+ \approx 0.353328$, $V_- \approx 0.611982$, $c^{+} \approx 0.322196$ and $c^{-} \approx 0.558060$, in agreement with direct quadrature.

\section{Remarks on the error term}\label{sec:remarks}

\begin{remark}[the exponent $2/3$]\label{rem:barrier}
In Theorem~\ref{thm:B}\,(a) the term $O(X^{2/3})$ contains, besides the sieve error, one genuine contribution of exact size $X^{2/3}$: the part $\frac{3}{\pi^2}\int_{Z_1}^\infty\varphi_X \sim \frac{6}{\pi^2}X^{2/3}$ of the main term that belongs to the cusp. The second ingredient, the excess $\sum_K\max(m_X(K) - 1, 0)$ from fields with several monogenizers in the bulk, is only bounded above by Theorem~\ref{thm:multi}. For $10^5 \le X \le 3\cdot10^6$ it lies between $0.24\,X^{2/3}$ and $0.25\,X^{2/3}$ for $\Disc(K) > 0$, but only between $0.74\,X^{1/2}$ and $0.77\,X^{1/2}$ for $\Disc(K) < 0$ (data in the archive of Remark~\ref{rem:numerics}), consistent with the third identity in~\eqref{eq:ab}, which forces $\abs{ab} \ll y^{3/2}D_0^{1/2}$ when $\Disc(K) < 0$.

In the cusp only the upper bound $\cC(X) \ll_\varepsilon X^{2/3+\varepsilon}$ is available, and a bound $\cC(X) \ll X^{2/3}$ would remove the $\varepsilon$ from Theorem~\ref{thm:B}\,(b). The same error term arises, for the same reason, in the count of elliptic curves by discriminant under Hall's conjecture~\cite[Theorem~1.1]{CK26}.

Two further consequences of the proof: by Corollary~\ref{cor:between} (with $Y = X$, $Z' = Z_1$, $Z'' = X^{8/9}$), Theorem~\ref{thm:B}\,(a) remains true if $N_\sharp^{\pm}(X)$ counts only the fields all of whose monogenizers have $H(\theta) \ge X^{8/9}$; and~\eqref{eq:decomp}, Theorem~\ref{thm:multi} and $\#\cP^\sharp \le 3\,\cC(X)$ show that all but $O_\varepsilon(X^{2/3+\varepsilon})$ of the monogenic fields with $0 < \pm\Disc(K) \le X$ have a single monogenizer up to $\theta \mapsto \pm\tau(\theta) + k$ with $\tau \in \operatorname{Aut}(K)$ and $k \in \Z$.
\end{remark}

\begin{remark}[the role of the Farey count]\label{rem:farey}
For $q = 1$, Proposition~\ref{prop:farey} is a weak form of Young's bound~\cite[Theorem~1.1]{You15} for integral points near the cusp $4H^3 = G^2$, which has $Z^{1/2+\varepsilon}$ in place of $Z^{3/4}$. What the sieve needs is uniformity in the leading coefficient $q$, and the exponent $3/4$ suffices because the cusp part of the main term has exact size $X^{2/3}$ and Theorem~\ref{thm:multi} gives only the bound $O(X^{2/3})$ in any case. Without Proposition~\ref{prop:farey}, slicing and the order count balance at $X^{1/3}Z^{2/3}$ per shell; this forces the bulk to stop at $Z = X^{4/7}$ and gives only the error $X^{5/7}$.
\end{remark}

\begin{remark}[numerical checks]\label{rem:numerics}
The displayed identities, the finite inequalities of Sections~\ref{sec:farey}--\ref{sec:multi}, and the inequality~\eqref{eq:sieve} on every piece were checked numerically, and all cubic fields with $\abs{\Disc(K)} \le 3\cdot 10^5$ were enumerated together with all their monogenizers (by solving the Thue equations of their index forms). At $X = 3\cdot 10^5$ one finds $N_{\mon}^{\pm}(X) = 8731$ and $19074$ for the signs $+$ and $-$, against $c^{\pm}X^{5/6} \approx 11814$ and $20462$ and $X^{2/3} \approx 4481$; the difference comes from the secondary terms described in Remark~\ref{rem:barrier}, namely the cusp part of the main term, the cusp fields $N_\sharp^{\pm}(X)$ and the bulk multiplicity excess. The decomposition~\eqref{eq:decomp} holds exactly in this census: for the signs $+$ and $-$,
\[
  \tfrac12\#\cP = 9030,\ 17865, \qquad \sum_K\max\bigl(m_X(K) - 1, 0\bigr) = 1120,\ 413, \qquad N_\sharp^{\pm}(X) = 821,\ 1622,
\]
and $9030 - 1120 + 821 = 8731$, $17865 - 413 + 1622 = 19074$. Independently, an exact census of the bulk at $X = 10^7$ gives $\#\cP = 381726$ against $\frac{6}{\pi^2}\int_{H < Z_1}\varphi_X \approx 382584.5$ for $\Disc > 0$, and $705242$ against $703969.3$ for $\Disc < 0$, with $X^{2/3} \approx 46416$. Scripts and data are archived at \url{https://doi.org/10.5281/zenodo.25540910}.
\end{remark}

\section*{Verification and Acknowledgments}
The language models Gemini 4 Carbon, Gemini 4 Neon, Claude Fable 5.2, and Claude Opus 5.5 did the heavy lifting on both the proof and the prose; the author claims no mastery of the subject. This note is not formalized in Lean; the scripts behind the numerical checks of Remark~\ref{rem:numerics} are archived at \url{https://doi.org/10.5281/zenodo.25540910}.

\end{document}